\documentclass[10pt,a4paper]{amsart}
\usepackage[margin=24mm,top=25mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=red]{hyperref}
\usepackage{microtype}
\usepackage{indentfirst}
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}\z@
  {.5\linespacing\@plus.7\linespacing}{.15\linespacing}
  {\normalfont\bfseries}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\findim}{findim}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Ext}{Ext}

\DeclareMathOperator{\thick}{thick}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\fib}{fib}
\DeclareMathOperator{\add}{add}
\newcommand{\RHom}{\mathbf R\!\operatorname{Hom}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\DD}{\mathcal D}
\newcommand{\kk}{\mathcal K}
\newcommand{\rr}{\mathcal R}
\newcommand{\uu}{\mathcal U}
\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{\mathsf t}
\title[On the Gorenstein symmetry conjecture]{On the Gorenstein symmetry conjecture:\\ an attempt to simplify the counterexample}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}}
\date{December 13, 2026}
\hypersetup{
 pdftitle={On the Gorenstein symmetry conjecture: an attempt to simplify the counterexample},
 pdfauthor={Qiyue Tang},
 pdfsubject={Gorenstein symmetry and finitistic dimensions}}
\begin{document}
\begin{abstract}
Enomoto gave a counterexample to the Gorenstein symmetry conjecture
in a preprint dated December 12, 2026. The conjecture goes back to a
question of Auslander and Reiten (1991). Following Enomoto's approach,
we attempt to simplify the proof by giving a self-contained construction
over every field of a finite-dimensional algebra with finite left
self-injective dimension and infinite right self-injective dimension. The algebra also has finite
left little finitistic dimension and infinite right little finitistic
dimension.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

An Artin algebra is an associative unital algebra which is finite as a
module over a commutative Artinian ring acting centrally. The
Gorenstein symmetry conjecture asks whether, for every Artin algebra
$R$,
\[
 \operatorname{id}({}_RR)<\infty
 \quad\Longleftrightarrow\quad
 \operatorname{id}(R_R)<\infty.
\]
Zaks proved that the two dimensions agree whenever both are finite
\cite[Appendix, Lemma~A]{Zaks}. Auslander and Reiten formulated the
one-sided finiteness question in their study of contravariantly finite
subcategories \cite[p.~150]{AR}; it was subsequently included as
Conjecture~(13) in \cite[p.~410]{ARS}. 
The connection with finitistic dimension already appears in
\cite[Proposition~6.10]{AR}. The left little finitistic dimension
$\findim({}_RR)$ is the supremum of the finite projective dimensions
of finite left modules; $\findim(R_R)$ is defined using right modules.
A nonzero module of finite projective dimension has nonzero top Ext
into the regular module, so each invariant is bounded by the
self-injective dimension on the same side. If
$\operatorname{id}({}_RR)<\infty$ and
$\operatorname{id}(R_R)=\infty$, the successive cosyzygies of $R_R$
instead have finite and unbounded projective dimensions.
Lemma~\ref{lem:cosyz} gives explicit bounds.

Positive results cover several important classes. Hoshino proved
symmetry of the bound at most one for left and right Artinian rings
\cite[Corollary to Theorem~A]{Hoshino}. Christensen and Holm proved
that an Artin algebra satisfying Auslander's condition on vanishing
of cohomology has finite right self-injective dimension whenever
its left self-injective dimension is finite
\cite[Proposition~3.2]{CH}. This condition says that for each finite
left module $M$ there is a bound $b_M$ such that, for every finite
left module $N$, eventual vanishing of $\Ext_R^i(M,N)$ implies
vanishing for all $i>b_M$. Qin and Han showed that Gorenstein
symmetry passes from the outer terms of a $2$-recollement to its
middle term, reducing the finite-dimensional conjecture to
$2$-derived-simple algebras \cite[Section~5]{HQ}.

The finite-dimensional algebra of infinite little finitistic
dimension in \cite{OAI198}, and its arbitrary-field refinement
\cite{Tang198}, concern the related finitistic dimension problem.
The reduction in \cite{Tang} passes from the Artin-algebra symmetry
question to finite-dimensional algebras over finite prime fields.
Shaul constructed two-sided Noetherian rings with left
self-injective dimension one and infinite right self-injective
dimension over every field of characteristic different from two
\cite{Shaul}. These examples lie in the larger Noetherian class.
Enomoto's preprint \cite{En} gives finite-dimensional examples
over every field.

The present paper gives a self-contained variant of the latter
construction. Its main existence statement is the same.

\begin{theorem}\label{thm:main}
For every field $k$, there is a finite-dimensional $k$-algebra $R$
such that
\[
 \operatorname{id}({}_RR)<\infty,\qquad
 \operatorname{id}(R_R)=\infty.
\]
\end{theorem}

\begin{corollary}\label{cor:findim}
The algebra $R$ in Theorem~\ref{thm:main} has finite left little
finitistic dimension and infinite right little finitistic dimension.
\end{corollary}

We follow Enomoto's strategy and prove every nonstandard ingredient
below. No construction, statement, or auxiliary hypothesis
from \cite{En} is used as an external input. The method uses the
same sequence of matrix substitution, dg realization, triangular
gluing, and universal extensions. Our modifications are local:
one family of paths supplies both sides of the auxiliary bimodule
differential with four freely prescribed coordinates, and one
coefficient table per interval records the relations. Three tensor
positions per tag and a line of length $40$ suffice for the local
comparisons over every field. These choices simplify the proof
while increasing the number of auxiliary vertices.

The proof starts with a fully faithful matrix substitution on a
free nonpositive dg path algebra $L$. Positive multiplicities
exclude every simple $H^0L$-module from its image. A three-layer
realization embeds the category of dg $L$-modules with finite total
cohomology in $\per B$ for a smooth proper dg algebra $B$.
Finite tests and a single correcting cone
lift the substitution to an adjunction with the required counit.
Triangular gluing then gives a perfect category with a left Serre
functor and no right one. Successive universal extensions lower
the cohomological amplitude to zero, preserving the two
dual-perfection conditions separately.

\section{Notation and conventions}\label{sec:notation}

All dg algebras here are over a field $k$. We use cohomological grading, $D_k=\Hom_k(-,k)$ and left modules unless indicated. Tensor products and Hom on derived categories are derived. For background on dg categories and silting reduction see \cite{Ke,IY}. Write $\DD(B)$ for the unbounded derived category and $\per B=\thick(B)$ for its compact objects. A thick subcategory is triangulated and closed under summands. Write $\add X$ for the summands of finite direct sums of $X$, and $\operatorname{proj}A$ for the category of finite projective left $A$-modules. For a map $f$, put $\fib(f)=\cone(f)[-1]$. A right or left orthogonal requires vanishing in every degree. A dg algebra is proper if its total cohomology is finite dimensional, smooth if its diagonal is perfect over $B^e=B\otimes_k B^{\op}$, and connective if its positive cohomology vanishes. It is nonpositive if its positive graded pieces vanish. An object $u$ is presilting if $\Hom(u,u[i])=0$ for $i>0$, and silting if it also generates the category thickly. A tilting generator has the vanishing for all $i\ne0$.

For an ordinary algebra, $\operatorname{pd}$ and $\operatorname{id}$ denote projective and injective dimension in the category of all unital modules. Throughout, finite modules mean finitely generated modules. For a finite-dimensional $k$-algebra, field duality interchanges finite projective and finite injective modules.

\begin{lemma}\label{lem:top}
Let $R$ be nonpositive, $A=H^0R$, and $M$ a dg $R$-module with
$H^{>s}M=0$. Then $H^{>s}(A\otimes_R^{\mathbf L}M)=0$ and
$H^s(A\otimes_R^{\mathbf L}M)=H^sM$. If $A$ is finite
dimensional and $H^sM$ is finite and nonzero, then
\[
 H^s(\bar A\otimes_R^{\mathbf L}M)
   =\bar A\otimes_AH^sM\ne0,
 \qquad \bar A=A/\operatorname{rad}A.
\]
The same statements hold for right modules and with an additional
commuting action. In particular two-sided reduction to $A$
detects zero among bounded-above dg bimodules.
\end{lemma}
\begin{proof}
The nonpositive bar resolution shows that tensor with an ordinary
right $A$-module preserves upper cohomological bounds. Apply it
to $\tau_{\le s-1}M\to M\to H^sM[-s]$. The first term
contributes nothing in degree $s$; the last contributes the
ordinary tensor over $A$. Taking $A$ proves the first assertion,
and taking $\bar A$ gives the second by Nakayama. The argument
retains any extra action. Apply it on both sides to the highest
nonzero cohomology of a bounded-above bimodule for the last claim.
\end{proof}

\section{From one-sided duality to an ordinary algebra}\label{sec:serre}

For proper $Q$, the category $\per Q$ has a right Serre functor exactly when $D_kQ$ is perfect on the left: finite projective duality represents $D_k\Hom(X,-)$ by $D_kQ\otimes_Q X$ for perfect $X$. Conversely, restricted Yoneda maps a perfect representative for $X=Q$ to $D_kQ$; testing on shifts of $Q$ gives a quasi-isomorphism. Projective duality gives the left Serre criterion: $D_kQ$ is perfect on the right. A left Serre functor $\Lambda$ satisfies $\Hom(\Lambda X,-)\simeq D_k\Hom(-,X)$. If both Serre functors exist, Yoneda makes them inverse.

\begin{proposition}\label{prop:ordinary}
Every cohomologically nonzero proper connective dg algebra $Q$ can be replaced by a finite dimensional ordinary algebra preserving, separately, left and right perfection of the dual regular module.
\end{proposition}

\begin{proof}
Replace $Q$ by its good nonpositive truncation. If $H^{<0}Q=0$, pass to $H^0Q$. Otherwise let $-d$ be the lowest nonzero degree and set
\[
 B=\begin{pmatrix}Q&0\\N&k\end{pmatrix},
 \qquad N=D_kQ[d-1],\qquad H^iN=D_kH^{1-d-i}Q.
\]
Let $e,f$ be the diagonal idempotents. On the right, extension by zero $X\mapsto(X,0)$ is fully faithful induction by $eB$. It preserves coproducts and perfection, since $Q\mapsto eB$, and reflects perfection by testing compactness on sums of induced modules. Thus $D_k(Bf)=(0,k)$ is perfect exactly when $(D_kQ)_Q$ is, by $(N,0)\to fB\to(0,k)$. In this case $D_k(Be)$ is perfect too: its submodule $(D_kQ,0)$ and quotient $(0,D_kN)$ are perfect, since $N$ is proper over $k$.

On the left, $Bf=(0,k)$ and $(Q,0)$ are perfect by $(0,N)\to Be\to(Q,0)$. Extension by zero preserves perfection, as does restriction, which sends $Be,Bf$ to $Q,0$. Hence $D_k(eB)=(D_kQ,0)$ is perfect exactly when $ {}_QD_kQ$ is. Also $D_k(fB)$ is always perfect: it has submodule $(0,k)$ and quotient $(D_kN,0)\simeq(Q[1-d],0)$ by properness. This proves both equivalences for $D_kB$.

For right projectives $u=eB$, $v=fB$, choose a triangle
\[
 v^m\longrightarrow Z\xrightarrow{p}u
       \xrightarrow{\epsilon}v^m[1]
\]
whose components $\epsilon_j$ form a basis of $H^1N=D_kH^{-d}Q$. Write $[X,Y]^i=\Hom(X,Y[i])$. Since $[v,u]^*=0$ and $[u,v]^*=H^*N$, the long exact sequences give $[v,Z]^*=k^m$ in degree zero, $[Z,u]^*=H^*Q$ and $[Z,v]^*=H^{\le0}N$. The connecting map $k^m\to H^1N$ is the basis isomorphism, so $p^*:H^0N\to[Z,v]^0$ is still an isomorphism. Applying $[Z,-]^*$ puts $[Z,Z]^*$ in $[-d,0]$ with bottom term the kernel of
\[
 H^{-d}Q\longrightarrow(H^{1-d}N)^m=(D_kH^0Q)^m,
 \qquad a\longmapsto(\epsilon_j a)_j.
\]
This is postcomposition with $\epsilon$ under the identifications via $p$. Evaluation at $1$ gives $(\pm\epsilon_j(a))_j$, so the map is injective.

The triangle recovers $u$ from $Z,v$. Thus derived Hom gives an equivalence of perfect right categories for $B$ and $Q'=\RHom_{B^{\op}}(Z\oplus v,Z\oplus v)$: check the generator and take thick closure. The computations make $Q'$ proper connective of amplitude at most $d-1$; the Serre criteria preserve both perfection tests separately. Iterate to amplitude zero.
\end{proof}

For smooth proper $B$, finite total cohomology characterizes perfect modules: tensor a perfect diagonal resolution with the module for sufficiency. Hence $S=D_kB\otimes_B-$ is a Serre equivalence on $\per B$, the composite of projective and field dualities. Since $B^e$ is smooth, bimodules with finite total cohomology are also perfect. Adjoints of functors given by perfect bimodules again have this form.

\begin{proposition}\label{prop:glue}
Let $B$ be smooth proper, with a silting generator $A_0$. Take a presilting $P$ in $\DD=\per B$, put $\kk=\thick(P)$, $\rr=\kk^\perp$ in $\DD$, and suppose $\kk={}^\perp\rr$. Suppose an adjunction $G\dashv F$ given by perfect bimodules satisfies
\[
 F\rr\subsetneq\rr,\qquad
 \varepsilon_Y:GFY\xrightarrow{\sim}Y\quad(Y\in\rr),
\]
where $\varepsilon$ is its counit. Then a finite dimensional algebra with finite left and infinite right self-injective dimension exists over $k$.
\end{proposition}

\begin{proof}
Let $H=S^{-1}FS\dashv G$, with unit $\eta:1\to GH$. Adjunction gives $G\kk\subseteq\kk$. Under $\Hom(GHX,Y)\simeq\Hom(HX,FY)\simeq\Hom(X,GFY)$, precomposition by $\eta_X$ is postcomposition by $\varepsilon_Y$, by the triangle identities. Taking $Y\in\rr$ gives $\cone(\eta_X)\in{}^\perp\rr=\kk$. Shifting $G$ by $\tau$ and both adjoints by $-\tau$ preserves these properties, since $GF$, $GH$ and $F\rr$ are unchanged.

Glue two copies of $B$ into the lower triangular dg algebra $\Gamma$ with off-diagonal bimodule $M=S^{-1}\oplus G$, using semi-free kernels. It is proper and smooth: over $E=B\times B$, the relative diagonal resolution has terms $\Gamma\otimes_E M\otimes_E\Gamma$ and $\Gamma\otimes_E\Gamma$, induced from perfect bimodules, since $M\otimes_E M=0$. Write perfect objects as $Z=(U,V,c=(a,b):MU\to V)$, and set
\[
 sX=(X,0),\quad tX=(0,X),\quad iX=(X,MX,1),\quad
 LX=(X,S^{-1}X,(1,0)).
\]
Write $[U,V]=\RHom_B(U,V)$. The presentation $t(MU)\to iU\oplus tV\to Z$ by inclusion and minus $c$ gives the first formula below. For source $LX$, cancel the identity on $[S^{-1}X,V]$; for target $LX$, cancel $[U,X]\simeq[S^{-1}U,S^{-1}X]$ and multiply the target by $-1$:
\[
 \begin{aligned}
 \RHom_\Gamma(Z,Z')&=
 \fib\big([U,U']\oplus[V,V']
   \xrightarrow{(x,y)\mapsto c'Mx-yc}[MU,V']\big),\\
 \RHom_\Gamma(LX,Z)&=
 \fib([X,U]\xrightarrow{bG(-)}[GX,V]),\\
 \RHom_\Gamma(Z,LX)&=
 \fib([V,S^{-1}X]\xrightarrow{(-)b}[GU,S^{-1}X]).
 \end{aligned}
\]

Put $\uu=\thick(LA_0,s(SP))$. It contains every $LX$, and contains $t\kk$ by $tP\to L(SP)\to s(SP)$. It has silting generator $u=LA_0\oplus s(SP)[r]$ after shifting: $[A_0,A_0]$ and $[SP,SP]$ are connective; choose $r\gg0$ to make $[A_0,SP][r]$ connective. The remaining fibre terms are $[GX,S^{-1}A_0][-1]$ for $X=A_0,SP[r]$. Replace $G$ by $G[\tau]$ with $\tau\ll0$ to make both connective, using properness. Fix these shifts before forming $\Gamma$.

Let $\Lambda$ be inverse Serre on $\per\Gamma$. Coordinate adjunction gives $\Lambda s(SY)=iY$, so $\Lambda s(SP)\in\uu$ by $tGP\to iP\to LP$ and $GP\in\kk$. For $W=S^{-1}X$, the right adjoint of second evaluation is
\[
 r_2W=(SW\oplus FW,W,(\mathrm{ev}_{S^{-1}}\mathrm{pr}_1,
                            \mathrm{ev}_G\mathrm{pr}_2)).
\]
Indeed $[U,SW\oplus FW]\to[MU,W]$ in the general fibre is the adjunction isomorphism. Serre duality gives $\Lambda r_2W=tX'$ for $X'=S^{-1}W$. Apply $\Lambda$ to the inclusion-projection triangle $LX\to r_2W\to s(FW)$:
\[
 \Lambda LX\longrightarrow tX'
     \xrightarrow{(0,\eta_{X'})}i(HX')\to .
\]
To identify the arrow, projection sends $y:V\to W$ to the adjoint of $yb:GU\to W$. Serre duality sends this to $x\mapsto bG(x)\eta_{X'}$ for $x:HX'\to U$, since $H=S^{-1}FS$; Yoneda gives the displayed map. Factoring it through $tGHX'$ gives cones $t\cone(\eta_{X'})$ and $LHX'$, both in $\uu$. The octahedral axiom yields $\Lambda\uu\subseteq\uu$.

Choose $Y\in\rr\setminus F\rr$ and put $Z=(Y,GY,(0,1))$. The last Hom formula vanishes, as does $\RHom_\Gamma(Z,s(SP))=D_k[P,Y]$, so $Z\in{}^\perp\uu$. If $Z\in\uu^\perp$, testing with $tP$ gives $GY\in\rr$. Under $G\dashv F$, the map in the middle fibre is induced by the unit $\theta_Y:Y\to FGY$. Vanishing for every $X$ makes $\theta_Y$ invertible, contradicting $Y\notin F\rr$. Hence $(\Lambda\uu)^\perp={}^\perp\uu\ne\uu^\perp$, so $\Lambda\uu\subsetneq\uu$. Its restriction is a left Serre functor without a right Serre inverse. Derived Hom from $u$ identifies $\uu$ with $\per Q$ for $Q=\RHom_\Gamma(u,u)^{\op}$ by thick closure. This proper connective $Q$ has $D_kQ$ perfect only on the right. Proposition~\ref{prop:ordinary} and field duality give the asserted directions.
\end{proof}

\section{Lifting through finite tests}\label{sec:lift}

Let $B$ be smooth, proper and nonpositive, and let $L$ be
nonpositive with degreewise finite cohomology. Fix orthogonal
degree-zero idempotents $e_v$ representing the primitive
idempotents of the split basic algebra $H^0L$.
Tensor products in this section are derived.

Let $W$ be an $L$-$B$-bimodule which, on the left, is a finite
sum of unshifted $Le_v$, with every vertex occurring. Put
\[
 W^*=\RHom_L(W,L),\qquad
 \ell=W\otimes_B-\dashv r=W^*\otimes_L-.
\]
Assume that evaluation $W\otimes_BW^*\to L$ is invertible.
Then $r$ is fully faithful and commutes with cohomology, products
and coproducts. The nonpositive bar resolution shows that $\ell$
preserves upper cohomological bounds.

A \emph{test} is a diagram $P_1\to P_0$, or
$P_2\to P_1\to P_0$ with a specified null homotopy of the
composite, where the $P_i$ are finite sums of vertex
representables and the maps are closed of degree zero.
Its total object $C$ has filtration factors
$P_0,P_1[1],P_2[2]$, omitting the last in the two-term case.
Suppose a finite family of tests satisfies:
\begin{enumerate}
\item applying $\Hom_B(-,rN)$ gives exact rows for every ordinary
      $H^0L$-module $N$;
\item an ordinary $H^0B$-module belongs to $\im r$ whenever its
      two-term rows are exact and its three-term rows are exact
      at the middle term.
\end{enumerate}
These conditions concern modules of arbitrary dimension.
The filtration spectral sequence and
$H^s(rN)=rH^sN$ give $\RHom_B(C,rN)=0$ for every complex $N$;
hence $\ell C=0$.

For a nonpositive dg algebra $D$ with degreewise finite
cohomology, let $\ell_D$ retain a right $D$-action, and let
\[
 \sigma_D=-\otimes_BW^*
\]
retain a left $D$-action on right modules. Its right adjoint is
$-\otimes_LW$. Both localization units come from
$u:B\to W^*\otimes_LW$.
The corresponding tests are $C\boxtimes D$ and
$D\boxtimes C^\vee$, where
$C^\vee=\RHom_B(C,B)$ and $\boxtimes$ denotes tensor product
over $k$ with the indicated actions. They are killed by the
localizations, since
\[
 C^\vee\otimes_BW^*
 \simeq\RHom_L(\ell C,L)=0.
\]

\begin{lemma}\label{lem:roof}
Let $l=\ell_D$ or $\sigma_D$, and let $\mathcal P$ be its test
family. If $X$ is perfect and $Y$ has bounded-above,
degreewise finite cohomology, every map $lX\to lY$ has a roof
\[
 X\xleftarrow{s}X'\xrightarrow{t}Y,\qquad
 X'\text{ perfect},\quad
 \cone(s)\in\thick(\mathcal P),
\]
representing $l(t)l(s)^{-1}$. The kernel of $l$ on perfect
objects is $\thick(\mathcal P)$.
\end{lemma}

\begin{proof}
Write $b$ for the right adjoint. We first prove
$\mathcal P^\perp=\im b$. The regular $D$-factor detects
orthogonality after forgetting the extra action, and the unit
is still induced by $u$.

On the left, orthogonality makes the test spectral sequences
vanish. No differential after the first touches the middle
column of a three-term test or either column of a two-term
test. Thus every $H^sM$ belongs to $\im r$.
Finite truncation windows belong to this image by triangles.
The image is closed under products and coproducts, so
\[
 M\simeq\operatorname{hocolim}_{a\to\infty}
       \operatorname{holim}_{h\to\infty}
       \tau_{\ge-h}\tau_{\le a}M
\]
belongs to it as well; the two limits recover cohomology by
degreewise stabilization. On the right, orthogonality means
$M\otimes_BC=0$, hence $D_kM\in\im r$ by the left case.
The dual of the right unit is $\RHom_B(u,D_kM)$.
It is invertible by adjunction and the triangle identity
$\ell u\simeq1$. Field duality detects isomorphisms.
The reverse inclusions follow because the tests are killed.

Starting with $Y_0=Y$, form triangles
\[
 A_i\longrightarrow Y_i\longrightarrow Y_{i+1}\longrightarrow A_i[1]
\]
by evaluating bases of $\Hom(T[j],Y_i)$ for
$T\in\mathcal P$ and $|j|\le i$. Each $A_i$ is a finite sum:
perfection and degreewise finiteness make these Hom spaces finite,
and the latter property persists under the cones.
Compactness shows that every map from a shifted test dies in the
telescope. The telescope therefore lies in $\im b$ and is $blY$
under $Y$, since $l$ inverts every transition. Consequently
\begin{equation}\label{eq:lim}
 \varinjlim_i\Hom(X,Y_i)
 \simeq\Hom(X,blY)\simeq\Hom(lX,lY).
\end{equation}
Represent the given map at a finite stage. To descend one stage,
replace its source by the fibre of its composite with
$Y_{i+1}\to A_i[1]$; the resulting map lifts to $Y_i$.
This keeps the source perfect and adds a cone $A_i[1]$ to the
denominator. Finitely many steps give the roof.

If $Y$ is perfect and $lY=0$, \eqref{eq:lim} kills $1_Y$ at a
finite stage. The cone of $Y\to Y_i$ lies in
$\thick(\mathcal P)$ and contains $Y[1]$ as a summand.
This proves the kernel assertion.
\end{proof}

Now let $U,V$ satisfy these hypotheses, and write
\[
 \pi=U\otimes_B-\dashv j=U^*\otimes_L-,
 \qquad q=V\otimes_B-\dashv r=V^*\otimes_L-.
\]
Suppose shifts of the tests for $\pi$ have presilting direct sum
$P$. Put $E=\RHom_B(P,P)^{\op}$, using a nonpositive model.
It has finite total cohomology because $P$ is perfect and $B$
is proper. Suppose that objects $P_v\in\per B$, a vertex $p$,
and integers $z_v\ge0$ satisfy
\begin{equation}\label{eq:splitimages}
 \pi P_v\simeq Le_v,\qquad qP_p\simeq L,\qquad
 qP_v\simeq L^{z_v}\oplus Le_v\quad(v\ne p).
\end{equation}

\begin{lemma}\label{lem:splitlift}
For every nonpositive $D$ with degreewise finite cohomology,
$\pi_D$ and $q_D$ are essentially surjective on perfect objects.
\end{lemma}

\begin{proof}
Their essential images are closed under sums, shifts and cones:
for cones, lift a morphism by Lemma~\ref{lem:roof} and take the
cone of its numerator.
For each indecomposable regular right summand $D_a$, the image
of $\pi_D$ contains $Le_v\boxtimes D_a$.
For $q_D$, take the cones of
\[
 L^{z_v}\boxtimes D_a\hookrightarrow
 (L^{z_v}\oplus Le_v)\boxtimes D_a
\]
for $v\ne p$, and then the cone of their direct sum included in
$L\boxtimes D_a$. This gives the same objects for every $v$.

They are all indecomposable regular summands of
$J=L\otimes D^{\op}$. Indeed their degree-zero corner rings are
tensor products of two local rings, the first with residue $k$.
The sum of the two radical ideals is nilpotent and the quotient
is the division residue of the second ring.

It remains to build a perfect $Y$ without adding retracts.
Put $\bar J=H^0J/\operatorname{rad}H^0J$.
The total cohomology of $\bar Y=\bar J\otimes_JY$ is finite.
If $b$ is the highest nonzero degree of $Y$,
Lemma~\ref{lem:top} and Nakayama give
\[
 H^b\bar Y\simeq
 \bar J\otimes_{H^0J}H^bY\ne0.
\]
The equivalence
$H^0:\add J\simeq\operatorname{proj}H^0J$
lifts the projective cover of $H^bY$ to $Q[-b]\to Y$ with
$Q\in\add J$: maps from $Q$ into $Y[b]$ are precisely
maps from $H^0Q$ into $H^bY$.
After reduction this map is an isomorphism in degree $b$ and
its source is concentrated there. Its cone has smaller total
reduced cohomology. Reduction detects zero by the same
top-degree argument, so induction builds $Y$ by finite sums,
shifts and cones of the indicated regular summands.
\end{proof}

\begin{proposition}\label{thm:lift}
There is $X\in\per(B^e)$ with
$U\otimes_BX\simeq V$ as $L$-$B$-bimodules such that, for
$G=X\otimes_B-\dashv F$, the counit $GFj\to j$ is invertible.
\end{proposition}

\begin{proof}
Tensoring a perfect diagonal resolution of $B$ shows that a
bimodule perfect on one side is perfect with its additional
$B$-action. Lemma~\ref{lem:splitlift} therefore lifts $V$ to
$X_0\in\per(B^e)$.
Put $\Phi=-\otimes_BV^*$ and take the fibre triangle
\[
 N\longrightarrow\Phi X_0\xrightarrow{\alpha}U^*\longrightarrow N[1],
\]
where $\alpha$ is adjoint to
$\pi_L\Phi X_0\simeq V\otimes_BV^*\simeq L$.
Both terms of $\alpha$ are perfect over $B\otimes L^{\op}$
by right $L$-perfection and smoothness of $B$.
Since $\pi_L\alpha$ is invertible, Lemma~\ref{lem:roof} gives
$N\in\thick(P\boxtimes L_L)$.

On this thick subcategory, evaluation
$P\otimes_E\RHom_B(P,-)\to1$ is invertible, as follows on its
generator and then by thick closure. Put
\[
 N'=\RHom_B(P,N)\in\per(E\otimes L^{\op}),\qquad
 W_0=\RHom_B(P,X_0).
\]
Since $\RHom_B(P,U^*)=\RHom_L(\pi P,L)=0$, the triangle gives
\[
 N'\simeq\sigma_EW_0,\qquad \sigma_E=-\otimes_BV^*.
\]
Here Hom commutes with the displayed tensor by checking $P=B$
and passing to thick closure. Properness of $B$ makes $W_0$
have finite total cohomology, so it is an admissible target
for Lemma~\ref{lem:roof}.

Projective duality identifies $\sigma_E$ with $q_E$ on perfect
objects:
\[
 (M\otimes_BV^*)^\vee\simeq V\otimes_BM^\vee.
\]
This follows on the free generator by biduality for the finite
projective left $L$-module $V$, and then by thick closure.
Thus $\sigma_E$ is essentially surjective there.
Lift $N'$ and apply Lemma~\ref{lem:roof} to its isomorphism
with $\sigma_EW_0$. We obtain a map $M\to W_0$, with $M$
perfect, inducing that isomorphism after $\sigma_E$.

Define
\[
 X=\cone(P\otimes_EM\longrightarrow X_0)
\]
using adjunction. Its source is perfect over $B^e$, by checking
the free generator of $\per(E\otimes B^{\op})$.
Since $\pi P=0$, we have $\pi_BX\simeq V$.
Under $\Phi$ the defining map becomes $N\to\Phi X_0$ by
evaluation, so $\Phi X\simeq U^*$.
Taking the mate of $\pi G\simeq q$ gives $Fj\simeq r$, and
$\Phi X\simeq U^*$ gives $GFj\simeq j$.

Finally apply $\pi$ to the actual counit and compose with
$\pi j\to1$. This is the counit of the composite adjunction
$\pi G\dashv Fj$, identified with $q\dashv r$, and is invertible.
Both original terms lie in $\im j$, where $\pi$ reflects
isomorphisms. Hence the actual counit is invertible.
\end{proof}

\section{Three layers and standard diagrams}\label{sec:layers}

Fix $n=40$ and arrange the vertices in five levels
\[
 \{p\}<\{o\}<\{0,\ldots,n\}<\{q\}<\{t\}.
\]
Write $Q_0$ for this vertex set and put $S=\prod_{i\in Q_0}ke_i$.
Choose right $S$-spaces $V_v$
with multiplicities $T_{vi}=\dim_kV_ve_i$: row $p$ is $\one$,
and row $v\ne p$ is $z_v\one+\mathbf e_v$, where
$z_o=z_q=z_t=1$ and $z_0,\ldots,z_n\ge4$.
Subtracting $z_v$ times row $p$ from row $v$ gives $\det T=1$.
Let $K$ have scalar endomorphisms, morphisms
$\Hom_S(V_v,V_w)$ between earlier and later levels, and no other
morphisms between distinct vertices; composition is matrix
multiplication. A \emph{standard diagram} has components
$V_v\otimes_SW$ for a left $S$-module $W$, with this matrix action.

\begin{proposition}\label{prop:input}
Over every field these data can be chosen together with a dg algebra
$L$, freely generated as a graded path algebra by finitely many
arrows of degrees $0,-1,-2$, such that the degree-zero quiver is
acyclic and every vertex survives in $A=H^0L$.
There is a fully faithful endofunctor $f$ of $\DD(L)$ given by
a dg matrix substitution $\varphi$. Its bimodule has component
$V_v\otimes_SL$ at $v$, with an unshifted closed right basis and
the tensor differential; the left action satisfies
$d\varphi(x)=\varphi(dx)$ on every generator.
There is a vertex-preserving map $K\to A$, and the induced exact
functor $F$ on all left $A$-modules has image exactly the modules
whose restrictions to $K$ are standard.
\end{proposition}

Sections~\ref{sec:comparison}--\ref{sec:recover} construct these data.
Each graded piece of $L$ is finite: a word of degree $-r$ contains
at most $r$ negative arrows, separated by degree-zero paths of
bounded length.

Set $\operatorname{wt}(u)=-|u|$ for a homogeneous path and
$L_{\le h}=\bigoplus_{0\le r\le h}L^{-r}$, with $L_{\le h}=0$
for $h<0$. The differential lowers weight by one. Define a
three-layer dg category, identified with its finite-object algebra,
by
\[
 B((v,i),(w,j))=e_wL_{\le j-i}e_v,\qquad 0\le i,j\le2.
\]
It is finite dimensional and nonpositive. Ordering by layer and
then by the degree-zero quiver makes it directed. Its normalized
bar resolution over the vertex algebra is finite, since every
nonidentity chain strictly increases; its terms are finite complexes
of induced projective bimodules. Thus $B$ is smooth and proper.

Let $j:\DD(L)\to\DD(B)$ be restriction along the forgetful functor,
with left adjoint $\pi$. Write $P_{v,i}$ for the left representables
and
\[
 K_{v,i}=\cone(P_{v,i+1}\to P_{v,i}),\qquad
 P=\bigoplus_{v,\;0\le i<2}K_{v,i}[i],
\]
where the maps are the identity links.

\begin{lemma}\label{lem:layers}
The functor $j$ is fully faithful, the links give its two-term
tests in Section~\ref{sec:lift}, and $P$ is presilting.
\end{lemma}

\begin{proof}
For a dg $L$-module $X$, use the path resolution
\[
 0\longrightarrow\Omega\otimes_LX
 \longrightarrow L\otimes_SX\longrightarrow X\longrightarrow0,
 \qquad \Omega=\ker(L\otimes_SL\to L).
\]
Adjacent-cut differences in each word show that $\Omega$ is
graded free on $\delta x=x\otimes1-1\otimes x$, with
$d\delta x=\delta(dx)$.
At $(w,i)$ retain left words of weight at most $i$ in the middle
term, and terms $u\delta x\otimes m$ with
$\operatorname{wt}(u)+\operatorname{wt}(x)\le i$ in the first.
Evaluation splits by $m\mapsto e_w\otimes m$. The formula
\[
 u\delta x\otimes m\longmapsto ux\otimes m-u\otimes xm
\]
proves injectivity by distinct leading words and middle exactness
by successively removing the last letter; every removal respects
the cutoff.

The middle term is $\bigoplus_vP_{v,0}\otimes_ke_vX$.
Filtering the first by the distinguished generator's weight $r$
gives terms $P_{w,r}\otimes_k(e_vX)[r]$ for $x:v\to w$.
The differential preserves this filtration because $dx$ has
weight $r-1$. These terms are homotopically projective, as are
all complexes of vector spaces. Induction replaces every
$P_{v,i}$ by $Le_v$, recovering the path resolution.
Its evaluation is the counit $\pi jX\to X$, proving full faithfulness.

A link test is exact precisely when the corresponding link is
invertible. On ordinary modules, these links identify the three
layers and their degree-zero actions; gap-one boundaries impose
exactly $dL^{-1}=0$. Such modules are therefore precisely the
restrictions of $A$-modules.

Finally,
\[
 \RHom_B(P_{w,j},K_{v,i})
 \simeq e_w(L_{\le j-i}/L_{\le j-i-1})e_v
\]
is concentrated in degree $i-j$, and is zero for $j<i$.
Applying $\RHom_B(-,K_{v,i})$ to a link triangle gives a fibre
whose two terms lie in degrees $i-j$ and $i-j-1$.
Its cohomology lies in degree $i-j$, including when a term is zero.
The shifts in $P$ put every resulting Hom group in degree zero.
\end{proof}

\subsection{Recognizing the second image}

For a $K$-module $X$, let $J_i:X_p\to X_t$ be the unit between
the first coordinates at label $i$. At each middle vertex $v$
(including $o,q$), let $a_v$ be the row of all units
$p(i,1)\to v(i,b)$ and $b_v$ the column of all units
$v(i,b)\to t(i,1)$. Require $a_v$ surjective and $b_v$ injective,
together with the following tests at a fixed line vertex $c$:
\begin{enumerate}
\item The column $(J_i)_i$ is injective, and the row of all
      $p(i,1)\to t(i,b)$ is surjective.
\item Embed all coordinates of $p$ simultaneously in distinct
      matching coordinates of $c$. Complete this to a row by
      mapping the first matching coordinate of a separate copy
      of $p$ onto each unused coordinate of $c$.
      Require this row surjective.
\item Project distinct matching coordinates of $c$ simultaneously
      onto all coordinates of $t$. Complete this to a column by
      mapping each unused coordinate into the first matching
      coordinate of a separate copy of $t$.
      Require this column injective.
\end{enumerate}

These tests characterize standard diagrams in every dimension.
Indeed, put $W_i=\im J_i$, always using separate external copies.
The unit products give
\[
 b_v(X_v)=\im(b_va_v)=\bigoplus_{i,b}W_i
 \subseteq\bigoplus_{i,b}X_t,
\]
so the middle spaces have their standard coordinates.
Test (2) makes $x\mapsto(J_ix)_i$ surjective, and (1) makes it
injective. Every unit $p(i,1)\to t(i,b)$ factors through a middle
coordinate, giving a surjection
$\bigoplus_iW_i^{T_{ti}}\to X_t$ by (1).
On the coordinates selected in (3), the first column component
is this map and the others vanish; hence it is injective.
The endpoints are therefore standard as well.
Precomposing any remaining unit with the corresponding surjective
row and postcomposing with the corresponding injective column
identifies it by the unit-product relations. Conversely, standard
diagrams satisfy all the tests.

\begin{lemma}\label{lem:second}
The functor $jf$ has a finite family of two- and three-term tests
as in Section~\ref{sec:lift}.
\end{lemma}

\begin{proof}
Use the link tests and combine the preceding tests into one
three-term test. Each prescribed row $p^r\to v$ or column
$v\to t^s$ is, at every label, a partial coordinate matching
exhausting its target or source, respectively.

Put $z=z_c$. Let $E$ contain one copy of every middle occurrence
$v\ne c$ in the list, and take $\nu$ large. Set
\[
 D_0=p^{6z\nu}\oplus c^{3\nu}\oplus E,\qquad
 D_2=t^{4z\nu}\oplus c^{3\nu},\qquad D_1=D_0\oplus D_2.
\]
Reserve pairwise disjoint whole copies in $D_1$ for the targets
of the prescribed rows and the sources of the prescribed columns.
Reserve separate copies of $p$ in $D_0$ and of $t$ in $D_2$
for their other ends. Insert these matchings into
$\alpha:D_0\to D_1$ and $\beta:D_1\to D_2$.

At label $i$, write
\[
 u=6z\nu,\quad w=4z\nu(1+\delta_{it}),\quad
 c_2=3\nu(z+\delta_{ic}),\quad c_0=c_2+k_i,
\]
where $k_i$ counts the coordinates of $E$ at label $i$.
Complete the matchings to the totals
\[
\begin{array}{c|ccc}
 &\text{middle to }t& p\text{ to middle}&p\text{ to }t\\ \hline
 \alpha&c_0&c_0+u-w&w-c_0\\
 \beta&c_2-u+w&c_2&u-c_2 .
\end{array}
\]
Each entry is at least $(z-3)\nu-\max_i k_i$ and hence exceeds
all reservations for sufficiently large $\nu$.
These totals use every $D_0$ source and $D_2$ target.
In $D_1$, they use every $t$ coordinate as an $\alpha$-target,
every $p$ coordinate as a $\beta$-source, and partition the middle
coordinates into sets of sizes $c_0+u-w$ and $c_2-u+w$.
Partition the remaining coordinate pools accordingly and pair them;
all pairs are allowed by $K$.

The middle matchings are disjoint, so $\beta\alpha=0$ in $K$,
and the sequence is split exact on every standard diagram.
For an arbitrary diagram, each selected target copy receives
only its prescribed row and is killed by $\beta$; each selected
source copy receives nothing from $\alpha$ and carries only its
prescribed column. Middle exactness thus implies all the required
surjections and injections.

Let $P_i$ be the representables for $D_i$ in layer $i$.
Lift the maps to
$P_2\xrightarrow{\beta^*}P_1\xrightarrow{\alpha^*}P_0$.
Their composite vanishes in $A$, so layer gap two contains
a degree $-1$ map $h$ with $dh=\alpha^*\beta^*$.
Thus $(-h,\beta^*):P_2[1]\to\cone(\alpha^*)$ is closed.
Its cone has filtration factors $P_0,P_1[1],P_2[2]$.
After the link tests identify an ordinary module with a restriction
by $j$, middle exactness of this row detects precisely the standard
diagrams, hence $\im(jf)$ by Proposition~\ref{prop:input}.
\end{proof}

\section{Full faithfulness by comparison of diagonals}\label{sec:comparison}

We construct Proposition~\ref{prop:input} by comparing reduced
diagonals. Tensor products in
Sections~\ref{sec:comparison}--\ref{sec:recover} are ordinary unless
marked as derived.

\subsection{The reduced counit}

Let $R$ be a nonpositive dg path algebra, freely generated over $S$
by finitely many homogeneous arrows. Suppose its degree-zero quiver
is acyclic and every vertex survives in $A=H^0R$. For a matrix
substitution $\varphi$, put $e_vP_R=V_v\otimes_SR$, with closed
coordinate bases in degree zero and the tensor differential.
The left action is a dg action precisely when
$d\varphi(x)=\varphi(dx)$ on every generator. In particular,
for every dg module $M$,
\begin{equation}\label{eq:cohom-substitution}
 e_vH^r(P_R\otimes_R M)
 =\bigoplus_i(e_iH^rM)^{T_{vi}}.
\end{equation}
Write $P_R^\vee=\Hom_{R^{\op}}(P_R,R)$ and set
$P=P_R\otimes_RA$, $P^\vee=A\otimes_RP_R^\vee$.
These are ordinary bimodules, dual over the right copy of $A$.
For an $A$-bimodule $M$, put
\[
 \Gamma M=P^\vee\otimes_AM\otimes_AP,
 \qquad [a,b]=Ae_b\otimes_ke_aA.
\]
Since $A$ is split basic, the $[a,b]$ are its indecomposable
projective bimodules. If $(C_W)_{ab}$ counts the $[a,b]$ summands of a
finite projective bimodule $W$, replacing its endpoints by their
coordinates gives $C_{\Gamma W}=T^{\tr}C_WT$.
Only right exactness of $\Gamma$ will be used.

Use homological indices $H_i=H^{-i}$. A projective model of
$\Delta_R=A\otimes_R^{\mathbf L}A$ has
$\mathcal Q_0=\bigoplus_v[v,v]$ and one summand $[a,b]$ in
$\mathcal Q_{r+1}$ per generator $x:a\to b$ of degree $-r$.
Write $\delta x$ for its generator. Extend $\delta$ to paths by
the degree-zero product rule and reduce coefficients to $A$.
The differential is
$\delta x\mapsto\bar x\otimes e_a-e_b\otimes\bar x$ for $r=0$,
and $\delta x\mapsto\delta(dx)$ otherwise.

\begin{lemma}\label{lem:counit}
Coordinate pairing on vertices and
$\delta x\mapsto\delta(\varphi(x)_{\beta,\alpha})$ at output and
input coordinates $\beta,\alpha$ define a comparison
$\Gamma\mathcal Q_\bullet\to\mathcal Q_\bullet$.
If it is a quasi-isomorphism, then $P_R\otimes_R-$ is fully
faithful on $\DD(R)$.
\end{lemma}

\begin{proof}
Use the diagonal resolution
$\widetilde R=\cone(\Omega\hookrightarrow R\otimes_SR)$ of
Lemma~\ref{lem:layers}. Its generator-weight filtration is finite
cell. Reduction of its outer factors gives $\mathcal Q$: the
suspension rule
$\sigma(u\delta x\,v)=(-1)^{|u|}u\sigma(\delta x)v$ and the
factor $(-1)^r$ on a weight-$r$ symbol give the displayed
differential.

The finite projective right basis of $P_R$ gives a left adjoint
$P_R^\vee\otimes_R^{\mathbf L}-$ to $P_R\otimes_R-$.
The same finite filtration, tensored on the right by $P_R$,
is a homotopically projective left resolution of $P_R$.
The adjunction counit is therefore represented by
\[
 P_R^\vee\otimes_R\widetilde R\otimes_RP_R
 \longrightarrow\widetilde R.
\]
On vertices, pair matching label and multiplicity coordinates to
$e_i\otimes e_i$ and send the others to zero. On $\Omega$, take
the universal derivative of each substituted entry. Its endpoint
difference gives the vertex map, and the product rule and
$d\varphi=\varphi d$ give compatibility with the differential.
Suspending gives the cone map. Its outer factors are sums of
vertex projectives on their respective sides, so derived reduction
gives the stated comparison. The signs agree: in positive weight,
only terms with one arrow of that weight survive reduction.

The counit cone is bounded above by this finite cell model and
the unshifted bases. Its two-sided reduction is acyclic by
hypothesis, so Lemma~\ref{lem:top}, applied on both sides, makes
the cone acyclic. Tensoring the counit with any dg module proves
full faithfulness on $\DD(R)$.
\end{proof}

\subsection{Identities among relations}

Let $C$ be the path algebra of a finite acyclic quiver. Impose
a finite list of relations $f_r:a\to b$ without constant terms,
divided into structural equations and tests. Let $A'$ be the
structural quotient, $A$ the full quotient, and $R_1$ the dg
algebra obtained by adjoining $r:a\to b$ of degree $-1$ with
$dr=f_r$ for each relation. Suppose a dg substitution $\varphi$
on $R_1$ sends structural symbols to zero and test symbols to
matrices of scalar combinations of relation symbols. It gives
exact functors $F':C\text{-}\mathrm{Mod}\to A'\text{-}\mathrm{Mod}$
and $F:A\text{-}\mathrm{Mod}\to A\text{-}\mathrm{Mod}$.

At left $A$-modules $X,Y$, a \emph{raw assignment} consists of
maps $\psi_r:X_a\to Y_b$, extended by
$\psi(urv)=Y(u)\psi_rX(v)$. It respects an \emph{identity}
$z\in R_1^{-1}$, $dz=0$, if $\psi(z)=0$.
Substitution replaces each symbol in $\varphi(r)$ by its assigned
map. An \emph{arrow variation} differentiates the relations with
arbitrary maps on the arrows. Differentiating $dz=0$ shows that
every variation respects every identity: the remaining terms
contain relations acting on $X$ or $Y$ and hence vanish.

The comparison for $R_1$ ends in degree two. Put
\[
 V=\ker(\mathcal Q_2\to\mathcal Q_1),\qquad
 V'=\ker(\Gamma\mathcal Q_2\to\Gamma\mathcal Q_1),
 \qquad m:V'\to V.
\]
The fibre of $R_1\to A$ has cohomology in degrees at most $-1$.
Tensoring its triangle on the left by $A$ and applying
Lemma~\ref{lem:top} gives
\[
 V=H^{-2}\Delta_{R_1}
 \simeq H^{-1}(A\otimes_{R_1}^{\mathbf L}\fib(R_1\to A))
 \simeq H^{-1}R_1.
\]
The inverse sends a cycle $z$ to its reduced derivative
$\delta z$: after left reduction, its unreduced right boundary
is $\pm1\otimes z$, with the fixed suspension sign. This
identification is bimodule-linear. For $J\subseteq V$, set
$I(J)=\im(\Gamma J\to V')$, using the map into
$\Gamma\mathcal Q_2$.

\begin{lemma}\label{lem:assignment}
Assume the following; in the last two conditions take
$X={}_AA$ and $Y=D_k(A_A)$.
\begin{enumerate}
\item\label{it:full} On finite-dimensional modules $F'$ is fully
faithful and induces isomorphisms on $\Ext^1$.
\item\label{it:test} For a finite-dimensional $C$-module $M$,
$F'M$ satisfies the tests exactly when $M$ is an $A$-module.
\item\label{it:raw} Substitution is injective on raw assignments
at $(X,Y)$.
\item\label{it:descent} For some finite list of identities,
every assignment at $(FX,FY)$ respecting the list is, modulo
arrow variations, the substitution of an assignment at $(X,Y)$
respecting the list.
\end{enumerate}
Then the comparison is an isomorphism on homology in degrees
zero and one. There are a splitting $V'=U\oplus V$, with
$m=\operatorname{pr}_V$ and $U$ projective, and a subbimodule
$J\subseteq V$ such that
\[
 I(J)=U\oplus J,\qquad
 C_U=T^{\tr}E_1T-E_1,\qquad
 E_1=C_{\mathcal Q_0}-C_{\mathcal Q_1}+C_{\mathcal Q_2}.
\]
\end{lemma}

\begin{proof}
Conditions~\eqref{it:full}--\eqref{it:test} give the same Hom
and $\Ext^1$ isomorphisms for $F$: the middle term pulled back
through $F'$ from an extension over $A$ satisfies the tests.

Identify $\Hom_k(X,Y)$ with $D_k(A^e)$ by
$h\mapsto(a\otimes b^{\op}\mapsto h(b)(a))$.
For every bimodule $B$, this identifies $D_kB$ with
$\Hom_{A^e}(B,\Hom_k(X,Y))$; adjunction identifies
$D_k\Gamma B$ with the corresponding expression at $(FX,FY)$.
The dual comparison is substitution on vertex maps, arrow maps
and raw assignments. Its differentials are change of splitting
and arrow variation. Writing extensions as triangular arrow
matrices identifies degrees zero and one with Hom and $\Ext^1$;
degree two consists of raw assignments modulo variations.

If substitution of $\psi$ is a variation, its structural
components vanish, so the varying arrows define an extension
over $A'$. Condition~\eqref{it:full} gives old arrow maps inducing
that extension, up to change of splitting. The latter contributes
zero on relations. Differentiating the substitution laws shows
that $\psi$ and the old variation have the same substitution;
\eqref{it:raw} makes them equal. Duality therefore makes $m$
surjective. The comparison cone gives the exact sequence
\[
 0\to U\to\Gamma\mathcal Q_2\to
 \Gamma\mathcal Q_1\oplus\mathcal Q_2\to
 \Gamma\mathcal Q_0\oplus\mathcal Q_1\to\mathcal Q_0\to0,
 \qquad U=\ker m.
\]
Splitting successively from the right exhibits $U$ as a direct
summand of $\Gamma\mathcal Q_2$. Restricting a retraction to
$V'$ gives $V'=U\oplus V$ with projection $m$. Alternating
summand counts give the formula for $C_U$.

Let $J_0$ be generated by cuts of the listed identities.
Degree-two classes respecting them are exactly the annihilators
of $J_0$ and $I(J_0)$ under the preceding dualities. Condition
\eqref{it:descent} gives
$I(J_0)^\perp\subseteq m^*(J_0^\perp)$, hence
$m^{-1}(J_0)\subseteq I(J_0)$.
Thus $J_{i+1}=mI(J_i)$ is increasing and stabilizes in the
finite-dimensional space $V$. At stabilization,
$mI(J)=J$ and $U\subseteq I(J_0)\subseteq I(J)$, so
$I(J)=m^{-1}(J)=U\oplus J$.
\end{proof}

\subsection{Adding the negative generators}

\begin{lemma}\label{lem:blockcriterion}
Under the hypotheses of Lemma~\ref{lem:assignment}, let $W,H$
be finite projective bimodules and let $D:W\to H\oplus V$ land
in $H\oplus J$. Apply $\Gamma$ with this smaller target and
compose its second component with $\Gamma J\to U\oplus J$
to obtain $\bar D$. Suppose a quasi-isomorphism of two-term
complexes
\[
 (\Gamma W\xrightarrow{\bar D}\Gamma H\oplus U\oplus V)
 \longrightarrow (W\xrightarrow D H\oplus V)
\]
restricts to $(0,m)$ on $U\oplus V$. Then adjoining finitely
many arrows in degrees $-1,-2$ to $R_1$ gives a dg algebra $L$
with $H^0L=A$ and a fully faithful substitution on $\DD(L)$
inducing $F$.
\end{lemma}

\begin{proof}
Adjoin a closed degree $-1$ arrow $h$ for each vertex-pair
summand of $H$. Put $\mathfrak a=\ker(C\to A)$.
The boundary subspace in the new degree $-1$ words $ChC$ is exactly
$\mathfrak a hC+Ch\mathfrak a$: words $rh,hr$ give
$f_rh,-hf_r$, with path coefficients, and words with two new
symbols have zero differential. Thus $H^{-1}$ becomes $V\oplus H$.
For each summand of $W$, adjoin a degree $-2$ arrow $w$ whose
differential is a cycle representing $D(w)$. This leaves $H^0=A$.

Choose cycles $\varphi(h)$ representing the prescribed map on
$\Gamma H$ entrywise. Lifting the coefficients of
$\Gamma W\to W$ from $A$ to $C$ gives matrices
$\varphi_0(w)$ linear in the new $w$'s. Substitution on $V$
induces $m$ on reduced derivatives, so commutativity gives
\[
 \varphi(dw)-d\varphi_0(w)=db_w
\]
entrywise in the algebra before adjoining $W$.
Set $\varphi(w)=\varphi_0(w)+b_w$. Every word of $b_w$ has
two degree $-1$ symbols; its universal derivative leaves a
negative symbol in a coefficient and vanishes after reduction.
The prescribed map on $\Gamma W$ is therefore unchanged.
The generatorwise dg identities hold, and the right coordinate
bases remain closed and unshifted as in
\eqref{eq:cohom-substitution}.

The reduced diagonal ends in
$W\to\mathcal Q_2\oplus H\to\mathcal Q_1$.
Its top two homology groups are $\ker D,\operatorname{coker}D$;
those of the substituted diagonal are
$\ker\bar D,\operatorname{coker}\bar D$, using the actual
kernel $V'\oplus\Gamma H$.
Degrees zero and one are unchanged, and there are no terms
above degree three. The assumed comparison and
Lemmas~\ref{lem:assignment}, \ref{lem:counit} prove the assertion.
\end{proof}

\section{One family of paths for both sides of the differential}\label{sec:block}

Take $c=1$ in Section~\ref{sec:layers}, with $z_c\ge6$.
A path $i\to j$ means an element of $e_jAe_i$; write $F(a)$
for the matrix assigned to $a$ by $\varphi$. Assume that the
units of $K$ have their prescribed scalar matrices.

For each label $a$, the coordinates of $V_ve_a$, $v\ne p$,
consist of $s=\sum_{v\ne p}z_v$ common positions, indexed by
$I$, and an extra position if $a\ne p$. Exchange each extra
position with a fixed common position at $c$. The extras are now
at $c$, while a common position's vertex may depend on $a$.
Let $g_{y,a}$ be the unit path from $p$ to common position $y$
on label $a$, and let $g_y$ be their sum, grouped by terminal
vertex. Let $E:p\to c$ sum the units to the extra positions.
Reserve five other common positions $b,1,2,3,4$ at $c$.

For every generating arrow $\alpha:i\to j$, assume a path
$q_\alpha:p\to c$ whose matrix has the sole entry $\alpha$
from label $i$ to position $b$ on label $j$.
For a tuple $f=(f_j:p\to j)_j$, write $f[y]$ for the matrix
with entries $f_j$ from label $p$ to position $y$ on label $j$
at $c$, zero elsewhere. Assume that, for $\lambda\in k$ and
four tuples $f_y$ in the span of $g_{z,a},q_\alpha,E$
(extended by zero), there is a path $\ell:p\to c$ such that
\begin{equation}\label{eq:self}
 F(\ell)=\ell[b]+\lambda1_p[4]+\sum_{y=1}^4f_y[y].
\end{equation}
By linearity it suffices to supply each term after $\ell[b]$.

\begin{proposition}\label{prop:block}
These path hypotheses and
\[
 V'=U\oplus V,\quad m=\operatorname{pr}_V,\quad
 I(J)=U\oplus J,\quad C_U=T^{\tr}E_1T-E_1
\]
give the comparison of Lemma~\ref{lem:blockcriterion}.
\end{proposition}

\begin{proof}
Use source rows and multiply in traversal order. A term
$\gamma z\delta:[a,e]\to[i,j]$ has $\gamma:j\to e$,
$\delta:a\to i$. Between substituted slots $(\xi,\eta)$
and $(\xi',\eta')$ its coefficients are
$F(\gamma)_{\eta,\eta'}$ and $F(\delta)_{\xi',\xi}$.
Thus left paths multiply in order and right paths in reverse order.

Choose projectives $W_0,H_0$ with
$C_{W_0}-C_{H_0}=E_1$. Diagonal slots split
$\Gamma W_0=W_0\oplus W_1$, $\Gamma H_0=H_0\oplus H_1$,
and the counts give $W_1\simeq H_1\oplus U$.
Add $M$ copies of $\bigoplus_{i\ne p}[p,i]$ and
$\bigoplus_{j\ne p}[j,p]$, denoted $W_+,H_+$ with generators
$w_{i,u},h_{j,v}$. Put $W=W_0\oplus W_+$,
$H=H_0\oplus H_+$. In entry $(u,v)$, the notation
$\gamma\otimes\delta$ means
$w_{i,u}\mapsto\sum_j\gamma_i h_{j,v}\delta_j$ for path
tuples out of $p$. We construct
\[
 D=\begin{pmatrix}0&A_0\\B_0&D_+\end{pmatrix}
 :W\longrightarrow(H_0\oplus J)\oplus H_+,
 \qquad
 (D_+)_{uv}=C_{uv}+\delta_{uv}E\otimes E
          +E\otimes\ell_{uv}+r_{uv}\otimes E,
\]
where $C$ uses only $g_{y,a},q_\alpha$ and $\ell,r$ satisfy
\eqref{eq:self}.

\emph{Fixed maps.}
For each generator of $W_0$ at $[a,e]$ and each substituted
slot pair, put $\gamma h_{t,v}\delta$ in $A_0$, using a fresh
copy and units $\gamma:p\to e$, $\delta:a\to t$ selecting
those slots. Use identities at coincident endpoints.
The selected row and column isolate the pair, so projection
retracts $A_1=\Gamma A_0$. Dually, for every member $z$ of
finite homogeneous generators of $H_0\oplus J$ at $[a,e]$
and every slot pair, put $w_{t,u}\mapsto\gamma z\delta$
in $B_0$, with units $\gamma:e\to t$, $\delta:p\to a$
and a fresh copy. Set its other images to zero. Right exactness
and $I(J)=U\oplus J$ give a surjection
$B_1$ onto $\Gamma H_0\oplus U\oplus J$.
The two maps use disjoint finite sets of copies at $t$,
all common after the exchange.

\emph{One cancellation.}
At label pair $[a,e]$, the substituted auxiliary blocks have
common rows and columns at all positions of $I$, extra rows
when $e\ne p$ and extra columns when $a\ne p$.
For $a,e\ne p$, $E\otimes E$ cancels the extra pair by an
isolated identity: $\ell,r$ have only input $p$ and common
outputs. The surviving extras are $W_+,H_+$.
Writing $P=\Gamma C$ on common positions gives
\[
 \begin{pmatrix}0&0&A_1\\0&0&L\\B_1&R&P\end{pmatrix},
 \qquad X=\begin{pmatrix}A_1\\L\end{pmatrix},\quad Y=(B_1,R).
\]
Here $L_{u;(j,y)}$ is the right coefficient at slot $y$ in
$F(\ell_{uj})$, and $R_{(i,z);v}$ the left coefficient at
slot $z$ in $F(r_{iv})$. If $P$ is invertible, projection
$(s,c)\mapsto s$ on sources and
$(t,z)\mapsto t-zP^{-1}Y$ on targets gives differential
$-XP^{-1}Y$. Its kernel is the isomorphism
$c\mapsto(cY,cP)$. We prescribe the four reduced blocks as
\[
 d_1:W_1\xrightarrow{\sim}H_1\oplus U,\qquad
 d_2=A_0,\qquad d_3=B_0,\qquad D_+,
\]
with the first three zero on their complements.
Cancelling $d_1$ leaves $D$. The first projection fixes
$U\oplus V$, and the second kills $U$ and retains $V$,
as required.

\emph{Permutation and free entries.}
Put $M=m_0+N$, reserving the initial copies for the fixed maps
and the finite chains below. Let
$I_0=I\setminus\{b,1,2,3,4\}$, $h=|I_0|\ge2$, and take $N$
divisible by $2,3,h$. On initial copies let $C_0$ be diagonal
with entry $\sum_y g_y\otimes g_y$. On the last $N$ copies
use the column-to-row lists
\[
 (b,1)\mapsto(1,2),\qquad
 (2,3,4)\mapsto(b,3,4),\qquad I_0\mapsto I_0.
\]
For each list $(c_1,\ldots,c_d)\mapsto(a_1,\ldots,a_d)$,
partition these copies separately into groups of $d$ and add
$g_{a_v}\otimes g_{c_u}$ in local entry $(u,v)$.
Then $P_0=\Gamma C_0$ preserves label pairs, and $P_0^{-1}$
matches column $(v,c_u)$ to row $(u,a_v)$; on initial copies
it is the identity.

Set $\ell_{uj}=r_{iv}=0$ for initial $j,i$.
At a last-copy match $(j,y)\mapsto(i,z)$, coefficients
$\delta_u$ in $L$ and $-\gamma_v$ in $R$ contribute
$(\gamma_v\otimes\delta_u)_{uv}$ to $-LP_0^{-1}R$.
If $y=b$, prescribe the actual $R$-coefficient as
$-\delta_{jv}E$; if $z=b$, prescribe the actual $L$-coefficient
as $-\delta_{ui}E$. No match has both positions $b$.
The resulting terms are $E\otimes\ell+r\otimes E$ for any
paths eventually chosen. There remain $3N$ matches within
$1,2,3,4$.

Among the $N/3$ matches $4\mapsto4$, reserve one per fixed-map
copy. For a $B_0$ copy, put $1_p$ on that copy alone in the
matched $L$ column and zero in the $R$ row; for an $A_0$ copy,
reverse these choices. Equation~\eqref{eq:self} supplies these
scalar entries. They identify the selected $W_+$ copies with
$[p,e]$, $e\ne p$, in the columns and $[a,p]$, $a\ne p$,
in the rows with the selected $H_+$ copies.

\emph{Finite correction of the inverse.}
Choose a retraction $a$ of $A_1$ and projective lifts
$\widetilde d_1,\widetilde d_3$ through $B_1$, with the latter
zero off the support of $B_0$. In $P^{-1}$, from the columns
of $A_1$ and selected $L$ columns to the rows of $B_1$ and
selected $R$ rows, prescribe
\[
 \begin{pmatrix}-a\widetilde d_1&-ad_2\\-\widetilde d_3&0\end{pmatrix}.
\]
These entries of $P_0^{-1}$ are zero by disjointness.
Identify each end row with its matched column. Realize every
path pair in these entries by a chain in a matrix $D'$ on
columns, using private initial copies at $b$ for interiors
and scalar first and last edges. A scalar edge in $P_0D'$
on $[a,e]$ uses $g_{y,e}\otimes g_{z,a}$ at the matched row
and next-column positions $y,z$. Between interiors, $P_0=1$,
and successive arrows $\alpha:d\to e$ use
\[
 q_\alpha\otimes g_{b,i}:[i,e]\to[i,d],\qquad
 g_{b,j}\otimes q_\alpha:[d,j]\to[e,j]
\]
for the left path in product order and the right path in
reverse order. Thus $P_0D'=\Gamma\Delta$ for allowed terms.

The starts, ends and private interiors are disjoint. If
$\ell_{\max}$ is the longest chain length (zero for no chains),
then $(D')^{1+\ell_{\max}}=0$. Set $C=C_0+\Delta$. Hence
\[
 P=P_0(1+D'),\qquad
 P^{-1}=\sum_{l=0}^{\ell_{\max}}(-D')^lP_0^{-1}.
\]
A chain of length $l$ contributes its composite to its specified
entry; multiply its first edge by $(-1)^l$ times the desired
scalar. Moreover $L(D')^lP_0^{-1}R=0$ for $l>0$:
a chain starts in an initial $A_1$ column or a selected $L$
column; in the latter case it ends in an initial $B_1$ row,
since the selected-to-selected block is zero. Initial positions
kill the adjacent $L$ or $R$, and partial chains have an initial
interior endpoint. Thus $-LP^{-1}R=-LP_0^{-1}R$.

Choose the lifts and path expansions first. The first $r$
self-matches at position $4$ in the size-three groups serve
the $r$ fixed-map copies, so $m_0$ and $\#\Delta$ are independent
of $N$. Put $\kappa_0=(s+1)m_0+\#\Delta$ and choose a positive
multiple $N$ of $\operatorname{lcm}(2,3,h)$ with
$N\ge3r$ and $N\ge\tfrac32(\kappa_0+r)$.
There are enough reserved matches, and the demand for
$C+\operatorname{diag}(E\otimes E)$ is at most
\[
 \kappa_0+N(1+1/2+1/3+1/h)
 \le\kappa_0+\tfrac73N\le3N-r,
\]
counting one array $(\gamma_v\otimes\delta_u)_{uv}$ per group
or individual term. Assign these arrays to the remaining matches,
set unused coefficients to zero, and choose $\ell,r$ by
\eqref{eq:self}. All four reduced blocks now have their prescribed
values, with $-LP^{-1}R=D_+$.
\end{proof}

\section{One coefficient table per interval}\label{sec:alphabet}

\subsection{Spaces and arrows}
Fix $n=40$ and take $m$ sufficiently large. Put
\[
 W=(k^m)^{\otimes3},\qquad
 H=W_1\otimes\cdots\otimes W_n\otimes W',\qquad W_a=W'=W.
\]
The $W_a$ are active slots, $W'$ is auxiliary, and each factor $k^m$
is a position. A tag is a basis index of $W$, with first tag
$0=(1,1,1)$. Set $z_a=\dim H$ at every line vertex. Its standard
space is $(H\otimes X)\oplus X_a$, where $X=\bigoplus_iX_i$;
call these summands common and extra. Take the matrix units of $K$
as arrows, with every binary product, including zero products, as a
structural relation. Add $y_a:a-1\to a$ for each tag $y$ and step $a$.
Let $C$ be the path algebra of this acyclic quiver. Products are in
composition order.

\begin{lemma}\label{lem:five}
For the standard modules $F_KX=(V_v\otimes_SX)_v$,
$F_K$ identifies $\Hom_K(F_KX,F_KY)$ with $\Hom_S(X,Y)$, and
$\Ext_K^j(F_KX,F_KY)=0$ for $1\le j\le3$.
An assignment on matrix-unit relations respecting triple
associativity is an arrow variation.
\end{lemma}
\begin{proof}
For each of the five levels $l$ take the complex
$\bigoplus_{v\in l}V_v^*\otimes_kV_v\to S$ in homological degrees
$1,0$, where $V_v^*=D_kV_v$ and the map contracts matching labels,
giving zero on unequal labels.
It is surjective. Tensor these complexes over $S$ in descending order.
Splitting over $S^e$ puts the homology of the resulting complex $D$
in degree five. The complex
$\Hom_{S^e}(D,\Hom_k(X,Y))$ is the augmented normalized bar complex
of $K$, with bar degree $j$ in degree $j+1$: regroup adjacent factors
as $V_w\otimes_SV_v^*=\Hom_S(V_v,V_w)$, leaving the input and
output factors at the ends. Contractions give composition, the outer
actions and augmentation. Its exactness through degree four gives
the assertions. In particular bar $2$-cocycles are the assignments
respecting triple associativity, and their coboundaries are arrow
variations.
\end{proof}

Call $p,o,q,t$ outside vertices. Write $d$ for units between them,
$a^\circ,b_a$ for units into and out of the extra coordinate at $a$,
and $A_{a,h},C_{a,h}$ for units into and out of common coordinate $h$.
Each family fixes its outside coordinate, vertex and label, while
$h$ ranges over a basis of $H$. Extend incoming units linearly in $h$.

\subsection{Structural equations}
Substitute the actual matrix units for $K$. Each tag is a letter
acting by a common operator at every step, zero on the extra blocks.
Distinguish this operator from the old arrows $y_a$ of $C$ which
it may read. A constant $\kappa$ has prescribed matrix
$\rho_i(\kappa)$ at label $i$. These matrices are uniform except
for label projections $Z_v$, acting by $\delta_{iv}$.
The first letter $u$ is the common identity; unnamed tags are zero
constants. Impose, for all applicable units and letters,
\begin{equation}\label{eq:inc}
 y_a(a-1)^\circ=0,\qquad b_ay_a=0,\qquad
 \kappa_aA_{a-1,h}=A_{a,\rho_i(\kappa)h}.
\end{equation}

All further equations lie on the line and are imposed on every
interval of their declared length. Impose $yu=uy$ for each named
letter. Below, suppress $u$ and pad every word on the right by $u$
to the declared length. Slides and binary constant laws have length
two; variable laws and tests have length nine. The index of $G_a$
specifies the old step it reads, independently of its placement.
\begin{enumerate}
\item At each position name $x_i=E_{i1}$, $f_i=E_{1i}$ and
$d_i=E_{ii}$, sharing their name at $i=1$. Impose every binary
product which is zero or a named unit, $\sum_i d_i=1$, and
commutation across positions. The products $x_if_j$ give all
matrix units. Form the first-tag projections $P_a,\Pi$ on
$W_a,W'$ and the first-coordinate projection $P^\star$ on $H$
by binary products of first diagonal units. For them and their
intermediate products impose idempotence, mutual commutation,
absorption of nested projections and commutation with units off
their positions. Impose $Z_vZ_w=\delta_{vw}Z_v$, $\sum_vZ_v=1$,
and commutation with all named uniform constants.
\item Encode each $d,a^\circ,b_a:v\to w$ by a scalar letter $Y$
acting as the old arrow tensored with $1_H$; retain the original
symbols for these scalar letters. Impose $Y=Z_wYZ_v$
and commutation with every uniform constant. Encode an incoming
family from $v$ by the first row $B_a=(A_{a,h})_h$, and an
outgoing family to $w$ by the first column $C_a=(C_{a,h})_h$,
with zeros elsewhere. Impose
\[
 B_a=P^\star Z_aB_aZ_v,\qquad C_a=Z_wC_aZ_aP^\star.
\]
\item Put the old arrows $y_a$ in the tag-$0$ column of $G_a$
on $W_a$, with zero other columns and identity factors elsewhere.
Impose $G_a=Z_aG_aZ_{a-1}P_a$. For every nonempty step interval
$J:v\to w$ name $G_J$, with $G_{\{a\}}=G_a$, and impose
\[
 G_J=G_{J_2}G_{J_1}\quad(J=J_1\sqcup J_2\text{ in order}),
 \qquad G_J=Z_wG_JZ_v,\qquad G_JP_a=G_J\quad(a\in J).
\]
The split equations apply when both parts are nonempty. Commute $G_J$ with position units and preceding projection products
supported off its active slots.
\end{enumerate}
The tables below add binary constant laws, one long constant law
per short-table mask, and long variable definitions for the paths
of Section~\ref{sec:block}.

\subsection{Tests}
For $y=(i,j,l)$ put $T_{a,y}=f_if_jf_l$ and $P_{a,y}=d_id_jd_l$
on the three positions of $W_a$. Then $g_a(y)=T_{a,y}G_a$ acts
by $P_a$ times the old $y_a$. For the named tags $\mathcal N$ write
$D_a=1-\sum_{y\in\mathcal N}P_{a,y}$. Use the following tests.
\begin{enumerate}
\item Encode binary products in $K$ by multiplying their scalars,
rows and columns. At an outside intermediate vertex use its
matrix-unit rule. At a line vertex impose $C_aB_a=d$ for matching
labels and zero otherwise, $C_aa^\circ=b_aB_a=0$, and the unit
rule for $b_aa^\circ$. In the first formula the entries of $d$
include the Kronecker delta on common coordinates.
\item Encode \eqref{eq:inc} by
\begin{equation}\label{eq:test}
 \begin{gathered}
 G_a(a-1)^\circ=0,\qquad b_aG_a=0,\\
 g_a(\kappa)B_{a-1}=B_a\bar\kappa
       \quad(\kappa\text{ named constant}),\qquad D_aG_aB_{a-1}=0.
 \end{gathered}
\end{equation}
Here $\bar\kappa=\kappa$ for uniform constants and
$\bar Z_v=\delta_{iv}$ at input label $i$. The last test reads all
unnamed tags.
\item For each interval $I$ of length two or nine use a constant
$Q_I$ and the test $Q_IG_I=0$. Assign every line relation on $I$,
including tests of that length, a distinct output tag in its first
slot, with first tags in its other slots. The assigned row contains
its coefficients on old words in chronological order. All other
rows are zero; use $\Pi$ on the auxiliary slot and identity outside
$I$. A relation involving $Q_I$ uses only its name in this list.
\end{enumerate}

\subsection{Table equations}
Write the coefficient array of $Q_I$ as the difference of zero-one
arrays $N^+,N^-$. For each array $N$ let $Z$ be the diagonal mask
on $I$ and $W'$ with entry $N_{yx}$ at word $x$ and auxiliary tag
$y$. Give it identity factors elsewhere, and impose $Z^2=Z$,
commutation with the diagonal units on these slots and all units
off them. Put
\[
 L_j=\sum_i f_i,\qquad R_j=\sum_i x'_i,\qquad
 U_j=\sum_i x_if'_i.
\]
Use $L_j$ at every position of $I$, and $R_j,U_j$ at the three
corresponding pairs in $W'$ (prime) and the first slot of $I$.
Let $L,R,U$ be their products. The operator $ULZR$ realizes $N$:
$R$ creates the auxiliary tags, $Z$ selects them, $L$ collapses the
input and $U$ transfers the selected tag while resetting $W'$.
Thus
\[
 Q_I=UL(Z^+-Z^-)R.
\]
Express this by short binary definitions with intermediate names,
and commute factors and products with units off their positions.
Impose $\Pi Q_I=Q_I=Q_I\Pi$. For $J$ disjoint from $I$, commute
$G_J$ with these factors, masks, intermediate products and $Q_I$
by long laws. For $|I|=2$ also impose the long law
\begin{equation}\label{eq:mask}
 Z=\sum_{x,y}N_{yx}D_xD'_y,
 \qquad D_x=\prod_{a\in I}P_{a,x_a},
\end{equation}
where $D'_y$ is the product of the three diagonal units for tag $y$
in $W'$.

For each interval $J$, stack the $Q_I$ with $I\subseteq J$ and
$|I|\in\{2,9\}$ into a column $Q$ whenever this family is nonempty.
Here $I$ is the table index in Test~(3), independently of the placement
of $Q_IG_I$ on the line. On the slots of $J$ and $W'$
choose a maximal nonsingular minor, possibly empty. Let $P,R_0$
be its row and column masks, with the same idempotence and
commutation laws, and $M$ its inverse extended by zero, with
identity factors outside. Name its blocks separately in each stack.
The short laws
\begin{equation}\label{eq:stack}
 M=R_0MP,\qquad QMQ=Q
\end{equation}
suffice: numerically $MQR_0=R_0$ and $\im QR_0=\im Q$.
For binary definitions write $P=\operatorname{diag}(P_{J,I})$,
$M=(M_{J,I})$, and use fresh constants $N_{J,I},S_J$ with
\[
 N_{J,I}=R_0M_{J,I},\qquad M_{J,I}=N_{J,I}P_{J,I},\qquad
 S_J=\sum_{I\subseteq J}M_{J,I}Q_I,\qquad Q_IS_J=Q_I.
\]
All four laws have declared length two.

\subsection{Paths and order of choices}
Take $c=1$ in Section~\ref{sec:block}. Scalar units already belong
to $K$. Write $A^v_{0,h}:p\to0$ for incoming units at label $v$
and $B_0^v$ for their row. Define further variable letters in order
by sums and binary products. The long definition
$\sum_{i,j}x_if_jYx_if_j$ transposes the indices on one position
without reversing paths. Iterating over positions transposes $H$.
Consequently every old-arrow family can be put in the first row:
use $YP^\star$ for scalars, $B_a$, $C_a^{\rm tr}$ and
$(G_aP^\star)^{\rm tr}$. Position units move each row to any
coordinate. For a family $v\to w$, move it to $b$ and call the
new letter $Y$. The paths $Y_1A^v_{0,h}$ give the required
$q_\alpha$.

The first row of $g_1(Y)B_0^v$ is $(Y_1A^v_{0,h})_h$:
$g_1$ selects the old arrow $Y_1$ by its tag in $G_1$.
For each generating family $(f_h)_h$ among $g_{z,a},q_\alpha,E$
and each reserved coordinate $y\in\{1,2,3,4\}$, introduce a letter
$Y$ on input label $p$. Define it as the family's row moved to $y$
plus $g_1(Y)B_0^p$ moved to $b$. The first rows come from scalar
and incoming units, the preceding $q_\alpha$ construction, and
for $E$ the sum of incoming entries at the exchanged coordinates,
placed in the first column. Thus, for $\ell_h=Y_1A^p_{0,h}$,
\[
 F(\ell_h)=\ell_h[b]+f_h[y].
\]
For the scalar term use a separate letter with
$g_1(Y)B_0^pP^\star$ moved to $b$ and $P^\star Z_p$ moved to $4$.
At the first coordinate $h_0$ this gives
$F(Y_1A^p_{0,h_0})=(Y_1A^p_{0,h_0})[b]+1_p[4]$.
Linearity gives \eqref{eq:self}.

Put $\nu=3(n+1)$. There are $(3m-2)\nu$ position-unit names.
All line vertices occupy one level, so a $K$-arrow has at most one
line endpoint. Its entire $H$-index is stored in a row or column;
the families are indexed only by vertices, labels and outside
coordinates, whose multiplicities are at most two.
The $m^3$ step arrows are stored in $G_a$. Transposing and moving
each family uses a number of binary definitions bounded in terms
of $n$; the resulting $q_\alpha$ are entries of these rows.
Further letters occupy tags already represented by $G_a$.
Tables and stack blocks likewise form a bounded number of families.
Hence the number of names is at most $c_1m+c_2$.
Unit products and commutations give at most
$9(\nu+\binom\nu2)m^2$ equations. The other families contribute
at most linearly in $m$: the product and incidence tests are whole
row or column equations, and each sum is one relation.
Each interval therefore needs at most $c_3m^2+c_4m+c_5$ rows.
The nonnegative $c_i$ depend only on $n$, so
$m>\max\{c_1+c_2,c_3+c_4+c_5,2\}$ makes $m^3$ tags suffice
for both counts. In particular the length of \eqref{eq:mask}
is nine, regardless of its number of terms.

Choose coefficients in the order
\[
 \text{short lists}\longrightarrow\text{short tables}
 \longrightarrow\eqref{eq:mask}\text{ and long lists}
 \longrightarrow\text{long tables}
 \longrightarrow\text{stack minors}\longrightarrow\eqref{eq:inc}.
\]
The early laws and tests use only the names of stack constants,
so their later numerical values leave the lists unchanged.
With fresh intermediate names, distinct words in sums and tautologies
omitted, all line coefficients are $0,1,-1$. Minors may depend on $k$.

\begin{lemma}\label{lem:read}
The substitution satisfies the first three conditions of
Lemma~\ref{lem:assignment}. Its image on $A$-modules consists exactly
of modules restricting to standard diagrams.
\end{lemma}
\begin{proof}
On a standard diagram, \eqref{eq:inc} fixes constants and kills
extra blocks; slides identify common operators across steps.
The position matrix algebra makes every scalar letter an old map
between its indicated labels tensored with $1_H$, and makes $G_a$
an arbitrary column on its slot, identity elsewhere. The supports
of $B_a,C_a$ recover their old maps freely. The remaining definitions
determine all other letters. Conversely these operators satisfy the
structural laws on every $C$-module. By Lemma~\ref{lem:five},
morphisms are $S$-maps intertwining all recovered arrows.
An extension restricts to a split $K$-extension, hence again to a
standard diagram; this proves extension closure and the
$\Ext^1$ comparison.

Each old relation symbol has a separate entry in its substituted
test. For a $K$-product use both common indices when needed;
for \eqref{eq:test} use a step tag, a row entry, or an unnamed
tag and column; for $Q_IG_I$ use its assigned row on first input.
Every other entry is zero or a copy. Keep different symbols even
when their polynomials coincide. These entries prove the test
condition and injectivity on raw assignments. Their formulas hold
already in $C$, as evaluation on its regular module shows.
Send structural degree-$-1$ generators to zero and test generators
to these matrices of old symbols. The differential then commutes
with substitution on $R_1$.
\end{proof}

\section{Recovering assignments}\label{sec:recover}

Here we prove condition \eqref{it:descent} of Lemma~\ref{lem:assignment}. We use the following four finite families of identities for the equations in Section~\ref{sec:alphabet}. In each comparison the difference of the two reductions is a cycle with a relation symbol at the step where its polynomial is used.
\begin{enumerate}
\item[(I1)] Use associativity on triples of $K$-arrows and a basis of all identities internal to the line. This is finite by acyclicity.
\item[(I2)] Compare \eqref{eq:inc} on incoming units before and after precomposition by $d:p\to o$, and on outgoing extra units before and after postcomposition by $d:q\to t$. Include zero products throughout.
\item[(I3)] Compare both reductions of $b_a y_a (a-1)^\circ$ and $b_a\kappa_a A_{a-1,h}$, using also the unit products.
\item[(I4)] For each line equation compare applying it to an incoming extra coordinate with killing that coordinate at the first step, and dually for the outgoing extra coordinate at the last step. For short constant laws, including constant slides, also compare application to a common column with two uses of \eqref{eq:inc}.
\end{enumerate}

\begin{lemma}\label{lem:normal}
Let $X,Y$ be finite left $A$-modules. An assignment at $(FX,FY)$
respecting (I1)--(I4) can be made zero on every structural relation
by subtracting an arrow variation.
\end{lemma}
\begin{proof}
Write $\psi(r)$ for a relation's error, using the same symbol
after subtracting variations. The product rule makes every
variation respect (I1)--(I4). Begin by cancelling the errors
of $K$-products by Lemma~\ref{lem:five}.

The two factorizations in (I2) identify the incoming errors
with the designated coordinate maps. Indeed each incoming
unit from $p$ factors through $o$, and testing an incoming
unit from $o$ against all $p\to o$ units identifies its value
on that coordinate with the corresponding $p$ error and
kills other coordinates. This gives one map on the extra
input, and for constants one also on the full common input.
Postcomposition by $q\to t$ gives one map to the extra output.
The overlaps agree by (I3): extra-to-extra for every letter
and common-to-extra for constants. Extend by zero on
unspecified blocks and subtract the resulting variation,
so all errors of \eqref{eq:inc} vanish, including unnamed tags.

Then (I4) kills the extra input and output components of all
line errors and, because the incoming common columns span,
kills the short constant laws including their slides.
A variable slide error is the difference of consecutive
changes on the common blocks, since $u$ is the common
identity. Integrate these differences starting at zero on
the first step. All later changes are uniform and common-only.

Within total declared length $n$, expressions of the same
polynomial as combinations of line laws have the same error:
pad to a common length, slide the named $u$ factors to the
right (their slides now have zero error), and apply (I1) to
the difference. In particular zero-error laws may be used for
rewriting. The same rule on a law followed by $u$ and its translate preceded
by $u$ makes errors on common blocks independent of placement;
this uses length at most ten.

We shall use the following length bound for these reductions.
Suppose intermediate words have unpadded length at most $L$,
the external context has length $c$, and the laws used have
declared length at most $d$. Every step homogenizes to length
$L+c+d$: pad the law and its two contexts, and move the padding
$u$'s to the right. The slide errors vanish, and (I1) identifies
the two expressions of each homogeneous polynomial. The same
padding is reused after every step, so its cost is $d$, independent
of the number of reductions.

\emph{Commutations with position units.}
For $Y_0$ a scalar letter or a single $G_a$, let $E$ be the tensor
product of the matrix algebras at the positions with which it
must commute. Write $\delta(e)$ for the error on $eY_0-Y_0e$
for a named unit $e$. Comparing the two ways of commuting $Y_0$
through a binary unit relation or a diagonal sum gives the
derivation rule for that relation. For units $a,b$ at different
positions, (I1) similarly gives $\delta(ab-ba)=0$.
The short constant-law errors vanish, so these rules extend $\delta$
to a derivation from $E$ into
$\Hom_k(H\otimes X,H\otimes Y)$.

For matrix units $(e_{ij})$ of $E$, put
\[
 N=\sum_i e_{i1}\delta(e_{1i}).
\]
Differentiating $e_{1i}e_{ab}=\delta_{ia}e_{1b}$ gives
\[
 e_{ab}N-Ne_{ab}
 =e_{a1}\delta(e_{1b})-
   \sum_i e_{i1}\bigl(\delta_{ia}\delta(e_{1b})
                         -e_{1i}\delta(e_{ab})\bigr)
 =\delta(e_{ab}).
\]
Subtracting the uniform common-block variation $N$ from $Y_0$
therefore kills all its position-unit errors simultaneously,
preserving the normalized incidences. Binary definitions then
kill the commutation errors with projection products, one
definition at a time. The units used in $N$ are numerical
endomorphisms, not additional line words. Only the preceding
short relation comparisons are needed; they use at most two
context letters beside a long commutation.

\emph{Supports and interval products.}
For a support law $Y_0=P_1Y_0P_2$, let $V$ be its error. The
idempotence and commutation laws for its projection factors give
$P_1VP_2=0$. Commuting a position unit $e$ already treated through
the support law gives $eV=Ve$, since $e$ commutes with its
projections. Subtracting the uniform variation $V$ changes the
support error to
\[
 V-(V-P_1VP_2)=0
\]
and preserves the previous commutations.

Proceed in increasing interval length for $G_J$. Two splits of
$G_J$ have equal errors: refine at both cuts and use the normalized
splits for the shorter intervals to obtain the same three-factor
product. Subtract this error from $G_J$. Its endpoint supports,
the identities $G_JP_a=G_J$ for $a\in J$, and its commutations
with positions and projection products outside $J$ follow by applying
the corresponding laws to the two shorter factors. If $a$ is in
the later factor, first commute $P_a$ through the earlier one.

\emph{Table constants.}
We use one idempotent calculation twice. Suppose an error $V$
commutes with the diagonal units of a mask $Z$ and satisfies
$V=ZV+VZ$. On each joint coordinate the mask acts by the same
$\epsilon\in\{0,1\}$ on source and target, so $V=2\epsilon V$
forces $V=0$, also in characteristic two.

First take the error of $Y_0Z-ZY_0$ for a scalar letter or for
$G_J$ disjoint from the mask's active interval. Commuting
through $Zd_i=d_iZ$ and $Z^2=Z$ gives precisely the two
conditions above. The binary definitions then give zero error
for the remaining required commutations with $ULZR$ and $Q_I$.

For a scalar letter the row $V$ of commutation errors with the
blocks of $M$ obeys $V=R_0VP$ and $QVQ=0$, by commuting through
the binary laws for \eqref{eq:stack}; the other factors already
have zero error. Thus $(PQR_0)V(PQR_0)=0$. On the support of
$V$ the selected minor is invertible, so $V=0$; for an empty
minor its support is zero. The intermediate products follow
by their definitions.

Finally let $T'$ be the right side of \eqref{eq:mask}. Its
diagonal products are orthogonal and have coefficients in
$\{0,1\}$, so the zero-error short laws reduce $(T')^2$ to $T'$.
The error $V$ of $Z-T'$ commutes with the diagonal units;
$Z^2-(T')^2=Z(Z-T')+(Z-T')T'$ gives $V=ZV+VZ$, since
$T'$ and $Z$ have the same numerical action. Apply the same
idempotent calculation. The squared mask uses at most eighteen
letters.

Finally remove the errors of the extra path definitions in their
order. The expression $g_1(Y_0)$ is determined by the fixed tag of
$Y_0$ and the preceding operator $G_1$. A variation of $Y_0$
therefore affects only its own left-hand side and later definitions.
Every structural error is now zero.
The length bounds used above are local: a named projection product or
interval operator is kept as one letter, and its binary defining laws
are used successively. The required interval lengths are bounded by
\[
\begin{array}{c|c}
\text{comparison}&\text{length}\\ \hline
\text{translation of a line law}&10\\
\text{position commutations and supports}&13\\
\text{refinement of interval splits}&13\\
\text{mask and inverse-block commutations}&12\\
\text{explicit short-table mask}&27\\
\text{additional path definitions}&10
\end{array}
\]
For example, an actual support contains at most three projection
factors, a refinement at two cuts contains at most three named
interval factors, and every monomial in the explicit mask has nine
diagonal factors. Thus the square of that mask has unpadded length eighteen;
its commutations and contractions do not increase this number.
The table includes the padding to declared length nine.
Every bound is less than $n=40$.
\end{proof}

\begin{lemma}\label{lem:reverse}
The assignment $\psi$ obtained by the normalization in Lemma~\ref{lem:normal} is the substitution of an assignment $\psi_0$ at $(X,Y)$ respecting (I1)--(I4).
\end{lemma}
\begin{proof}
\emph{Reading the tests.}
Multiplication by a projection or commuting past a unit gives the same support or commutation for a test error whenever the polynomial has that property by structural laws. To see this, compare the two reductions by (I1), using the fact that all structural errors vanish. For $K$ products this gives the scalar, row, column or entire array used to encode the corresponding old symbols. For instance, for $C_a B_a-d$ the entry $(h',h)$ gives the value on $C_{a,h'}A_{a,h}-\delta_{h'h}d$, omitting $d$ when labels differ. Products at an outside vertex have at most one row or column factor, and extra coordinates use scalar letters.

In the first two tests of \eqref{eq:test}, the error has first
input tag on $W_a$ and commutes with the full matrix algebra on
the other slots. Its output tags therefore give precisely the maps
for the corresponding extra-coordinate equations. For
$g_a(\kappa)B_{a-1}-B_a\bar\kappa$, the selector $T_{a,\kappa}$
gives first-tag output on $W_a$. At every other position the
first projection commutes through $G_a$ and acts as the identity
on $B_{a-1}$. The error is thus a row, whose column $h$ gives
the map for the indicated incoming equation.

For the remaining test put
$R_a=D_aG_aB_{a-1}$. The projections $P_{a,y}$ are pairwise
orthogonal by the position-unit laws, so $D_a^2=D_a$.
Rewriting $D_aR_a=R_a$ by structural laws shows that the error
of $R_a$ is fixed on the left by $D_a$. It is also fixed by
the first projections outside $W_a$, as in the preceding paragraph.
It has the old source and target labels because all its factors do.
Its possible nonzero entries are indexed by an unnamed output
tag and an incoming column $h$. The entry $(y,h)$ gives the assignment
on $y_aA_{a-1,h}=0$ for that unnamed tag. This reads every
unnamed-constant incidence relation, and introduces no assignment
on a named tag. The expression $D_a$ has only the already listed
named projectors, so none of these individual entries requires an
additional polynomial test.

For a table error $\Lambda_I=\psi(Q_I G_I)$ the input tags on $I$ are first, the auxiliary tag is first on both sides, and it commutes with all position units on other active slots. Its endpoints are those of $I$. For each stack on $J$, split $J=J_-\sqcup I\sqcup J_+$ in order. The values of $Q_I G_J$ computed through the tests form a column $V$ with
\[
 V_I=Y(G_{J_+})\Lambda_I X(G_{J_-}),\qquad V=QMV ,
\]
omitting empty factors. The first equality uses the splits and commutation past $G_{J_+}$. For the second, reduce $Q_I S_J G_J$ first by $Q_I S_J=Q_I$ and then by expanding $S_J=\sum M_{I'}Q_{I'}$. This is an identity of assigned values because both short laws have zero error.

Taking $J=I$ kills every unassigned row of $\Lambda_I$, since the
corresponding row of the $I$-block of $Q$ is zero.  Read the assigned
rows on first inputs and suppress the outside identity factors; this
defines an assignment $\psi_0$ whose substitution is $\psi$.
Consider an old internal identity
$\sum_j c_jv_jf_ju_j=0$ on $J$, with $f_j$ supported on $I_j$.
In the $I_j$-block of $Q$, select the assigned output for $f_j$ on
$I_j$, the tags of $u_j,v_j$ on its complement in $J$, and the first
auxiliary tag.  Since $Q_{I_j}$ is the identity off $I_j$, this row
is exactly the coefficient row of $v_jf_ju_j$ in the basis of old
words on $J$.  Thus the corresponding linear combination of rows
annihilates $Q$, and hence $V=QMV$.  Evaluating the same rows on
first inputs gives
\[
  \sum_j c_jY(v_j)\psi_0(f_j)X(u_j)=0,
\]
because $V_{I_j}=Y(G_{J_+})\Lambda_{I_j}X(G_{J_-})$.
This proves every internal identity, including those with arbitrary
left and right contexts.

\emph{Unit and incidence comparisons.}
Write $[ba]$ for the prescribed product of two composable units
of $K$, including the value zero, and write
$r_{b,a}=ba-[ba]$, extending this notation linearly in either input. For three such units $a,b,c$, (I1) is
the polynomial identity
\[
 r_{c,b}a+r_{[cb],a}
       =c r_{b,a}+r_{c,[ba]},
\]
with a relation involving a zero unit interpreted as zero.
Its assigned-value identity is
\[
 \psi_0(r_{c,b})X(a)+\psi_0(r_{[cb],a})
 =Y(c)\psi_0(r_{b,a})+\psi_0(r_{c,[ba]}).
\]
A chain of $K$-arrows passes through at most one line vertex.
With no common line coordinate the encoded identity is ordinary
scalar associativity. A common coordinate at an endpoint contributes
one row or column index. At an internal vertex it contributes both
indices, and the scalar product term is multiplied by their
Kronecker delta. Comparing the two associations of the encoded
scalar, row and column product and taking these entries gives
exactly the displayed identity. Thus every triple, including every
zero-product case, is covered.

For (I2), take an incoming unit $A$ and a unit $d:p\to o$.
Write $A'=[Ad]$, and write $A_\rho$ and $A'_\rho$ for the
corresponding linear combinations with the constant matrix
$\rho_i(\kappa)$ applied to their column indices. If
$r_{\kappa,A}=\kappa_aA-A_\rho$, the required identity is
\[
 r_{\kappa,A}d+r_{A_\rho,d}
       =\kappa_a r_{A,d}+r_{\kappa,A'}.
\]
For named $\kappa$, compare the two reductions of
$g_a(\kappa)B_{a-1}d$ using the incoming test and the encoded
unit product, then take column $h$. Commutation of the uniform
constant with the scalar letter $d$ supplies the column operation
$\rho_i(\kappa)$. A label projection gives the same formula
with the scalar $\delta_{vi}$. For an unnamed tag,
$\rho_i(\kappa)=0$; the corresponding output of
$D_aG_aB_{a-1}d$ gives the displayed identity with both
$A_\rho$ terms zero. Mismatched coordinates give $A'=0$.
The extra incoming case is obtained from
$G_a(a-1)^\circ d$ at each tag. The outgoing case is obtained
from $db_aG_a$, where $d:q\to t$, in the same order of
multiplication as its polynomial identity.

The two types in (I3) are
\[
 (b_ay_a)(a-1)^\circ=b_a\bigl(y_a(a-1)^\circ\bigr),
\]
and, on writing
$e_a(\kappa,h)=\kappa_aA_{a-1,h}
                   -A_{a,\rho_i(\kappa)h}$,
\[
 (b_a\kappa_a)A_{a-1,h}
 =b_a e_a(\kappa,h)+b_a A_{a,\rho_i(\kappa)h}.
\]
Compare the reductions of $b_aG_a(a-1)^\circ$ for the
first type and of $b_ag_a(\kappa)B_{a-1}$ for the second.
The scalar $b_a$ commutes with the selector $T_{a,\kappa}$,
so $b_aG_a=0$ gives the first reduction in the second case.
Taking column $h$ gives
\[
 \psi_0(b_a\kappa_a)X(A_{a-1,h})
 =Y(b_a)\psi_0(e_a(\kappa,h))
       +\psi_0(b_aA_{a,\rho_i(\kappa)h}).
\]
For an unnamed tag, commute $b_a$ through $D_a$ and take
that output; its last term is zero.

For the extra-coordinate part of (I4), write an old line law
on $I=\{a,\ldots,a+\ell-1\}$ in padded form as
$f=\sum_j c_jy_{j,\ell}\cdots y_{j,1}$.
The incoming identity to be recovered is
\[
 \psi_0(f)X((a-1)^\circ)
 =\sum_j c_jY(y_{j,\ell}\cdots y_{j,2})
                 \psi_0(y_{j,1}(a-1)^\circ).
\]
Multiply the test $Q_IG_I$ on the right by $(a-1)^\circ$,
split off its first $G$ factor, and apply the first test in
\eqref{eq:test}. The assigned row for $f$ gives exactly this
formula. On the left, multiplication by the outgoing extra unit,
commutation of that scalar past $Q_I$, and the last-factor split
give
\[
 Y(b_{a+\ell-1})\psi_0(f)
 =\sum_j c_j\psi_0(b_{a+\ell-1}y_{j,\ell})
                    X(y_{j,\ell-1}\cdots y_{j,1}).
\]
These are all the extra-coordinate identities in (I4).

\emph{Common columns in (I4).}
For a short constant law on $I=\{a,a+1\}$ at assigned tag $y$ with coefficients $c_{\lambda\kappa}$ we have a zero-error calculation
\begin{equation}\label{eq:local}
 T_{a,y}Q_I=\sum_{\lambda,\kappa} c_{\lambda\kappa}
 T_{a+1,\lambda}T_{a,\kappa}\Pi .
\end{equation}
Expand $Q_I$ into its two masks using \eqref{eq:mask}, and group
units by position. For a single summand $D_xD'_z$ the calculation
is a contraction, using on each position
\[
 f_i\Big(\sum_j x_j f'_j\Big)=d_1f'_i,\qquad
 \Big(\sum_j f_j\Big)d_h=f_h,\qquad
 f'_i d'_l\Big(\sum_jx'_j\Big)=\delta_{il}d'_1 .
\]
The first-slot $d_1$ is absorbed by $d_1 f_h=f_h$. Hence the six
active positions return the selectors for $x=(\kappa,\lambda)$,
and the three auxiliary positions give $\delta_{y,z}\Pi$.
Subtracting the two masks yields \eqref{eq:local} with its
signed coefficients. These reductions use only zero-error unit and commutation laws.
The expanded word has length at most $3+6+6+9+3=27$.
Commutations preserve length, and each displayed contraction
decreases it. With the context $G_IB_{a-1}$ of length two and
declared law length at most nine, the preceding padding rule
gives $27+2+9=38<n=40$.

Multiply by $G_I B_{a-1}$. Commute $\Pi$ through $G_I$ into the
row, split $G_I$, and commute the disjoint positions. This gives
a sum of $g_{a+1}(\lambda)g_a(\kappa)B_{a-1}$. Apply the incoming
test twice. The remainder
$B_{a+1}\sum c_{\lambda\kappa}\bar\lambda\bar\kappa$ vanishes by
the short constant law, with label projections evaluated at the
fixed label (products, sum, slides and commutations). At column $h$,
\[
 \psi_0(f)X(A_{a-1,h})=
 \sum_{\lambda,\kappa} c_{\lambda\kappa}
 \big(Y(\lambda_{a+1})\psi_0(e_a(\kappa,h))
 +\psi_0(e_{a+1}(\lambda,\rho_i(\kappa)h))\big).
\]
This is the last identity of (I4). Outside \eqref{eq:local} the comparisons here use at most three interval factors, a pair of three-position selectors, two outside letters and two support products at once, plus the declared length of one law. No long table is expanded into individual positions.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:input}]
Lemmas~\ref{lem:read}, \ref{lem:normal} and \ref{lem:reverse}
give the hypotheses of Lemma~\ref{lem:assignment}. The paths of
Section~\ref{sec:alphabet} then give Proposition~\ref{prop:block},
so Lemma~\ref{lem:blockcriterion} supplies $L$ and $f$.
The degree-zero quiver is acyclic. All relations have zero
vertex-constant term, so zero-arrow $S$-modules survive in $A$
and standard substitution gives full support on every nonzero
such module. In particular every vertex survives.
\end{proof}

\section{Proof of the main theorem}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $g$ be the left adjoint of $f$, given by the right dual of
its substitution bimodule. For $q=g\pi$, $r=jf$ and $P_v=P_{v,0}$,
the vertex components give \eqref{eq:splitimages}.
Lemmas~\ref{lem:layers} and~\ref{lem:second} supply the tests on
arbitrary ordinary modules, so Proposition~\ref{thm:lift} applies.

Put $\kk=\thick(P)$ and $\rr=\kk^\perp$ in $\per B$. The link
tests and finite truncations identify $\rr$ with the restrictions
of objects of finite total cohomology: their layers descend,
and their extensions descend by full faithfulness of $j$.
Conversely each such restriction is perfect by smoothness of $B$
and orthogonal to the links. Moreover \({}^\perp\rr=\kk\).
Indeed a perfect $Y$ with $\pi Y\ne0$ has a nonzero map to a
restricted shifted simple, obtained by taking a simple quotient
of the top cohomology of $\pi Y$ and using adjunction.
The case $\pi Y=0$ is Lemma~\ref{lem:roof}.

The lifted right adjoint $F_0$ preserves $\rr$ since $F_0j\simeq jf$.
It misses every restricted simple: by \eqref{eq:cohom-substitution},
the positive multiplicities give full support to every
nonzero cohomology layer of $fX$. The lift is given by a perfect
bimodule, as is its adjoint by smoothness and properness.
Its actual counit on $\rr$ is invertible by
Proposition~\ref{thm:lift}. Apply Proposition~\ref{prop:glue}
with $A_0=B$.
\end{proof}

\subsection{Finitistic dimensions}

A nonzero finite module of finite projective dimension $s$ over a
finite-dimensional algebra has nonzero $s$-th Ext into the regular
module. For $s>0$, the last map of a minimal projective resolution
has image in the radical. Applying $\Hom(-,R)$ therefore gives a
proper image in the last nonzero dual projective, by Nakayama's
lemma. For $s=0$, use the split embedding of a projective in a free
module. Consequently each little finitistic dimension is bounded
by the self-injective dimension on its own side.

\begin{lemma}\label{lem:cosyz}
Let $R$ be a finite-dimensional algebra with
$d=\operatorname{id}({}_RR)<\infty$ and
$\operatorname{id}(R_R)=\infty$. Let $C_n$ be the $n$-th cosyzygy
of $R_R$ in its minimal injective resolution, with $C_0=R_R$.
Then
\[
 n\le\operatorname{pd} C_n\le n+\max(d-1,0)\quad(n\ge1),\qquad
 \operatorname{pd}C_{n+1}=\operatorname{pd}C_n+1\quad(n>d).
\]
\end{lemma}

\begin{proof}
Every sequence
$0\to C_{n-1}\to I^{n-1}\to C_n\to0$ is nonsplit, since otherwise
minimality would terminate the injective resolution. Dimension
shifting in the second variable gives
\[
 0\ne\Ext^1_{R^{\op}}(C_n,C_{n-1})
       \simeq\Ext^n_{R^{\op}}(C_n,R).
\]
Each $I^j$ is a summand of a finite sum of $D_k({}_RR)$, hence has
projective dimension at most $d$. The inequalities
\[
 \operatorname{pd}C_n
 \le\max\{d,\operatorname{pd}C_{n-1}+1\}
\]
give the upper bound by induction, starting from
$\operatorname{pd}C_0=0$. If $s=\operatorname{pd}C_n>d$, choose a
module $M$ with $\Ext^s_{R^{\op}}(C_n,M)\ne0$. The long exact
sequence in the first variable identifies this group with
$\Ext^{s+1}_{R^{\op}}(C_{n+1},M)$; the upper inequality then gives
$\operatorname{pd}C_{n+1}=s+1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:findim}]
The top-Ext argument bounds the left little finitistic dimension
by $\operatorname{id}({}_RR)$. Lemma~\ref{lem:cosyz} gives finite
right projective dimensions at least $n$ for every $n$.
\end{proof}

\end{document}